\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{graphicx,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,shapes.geometric,decorations.pathreplacing}
\usepackage{fancyhdr,needspace,placeins}
\usepackage{microtype}
\usepackage{authblk}

\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{tcolorbox}
\tcbuselibrary{skins,breakable}

\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{Copper}{HTML}{9F4923}
\definecolor{Rule}{HTML}{B6C8CB}
\newcommand{\PaperKeywords}{factor sparsity, individual degree, Frobenius map, coefficient norms}
\usepackage[colorlinks=true,linkcolor=Accent,citecolor=Accent,urlcolor=Accent,
  linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Sparsity of Factors of Multivariate Polynomials},
  pdfauthor={Xuda Ye},pdfsubject={Bounds independent of the number of variables},
  pdfkeywords={\PaperKeywords}}
\usepackage[all]{hypcap}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:}\nobreak\nolinkurl{#1}}}

\numberwithin{equation}{section}
\theoremseparator{.}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[maintheorem]{Lemma}

\newtheorem{corollary}[maintheorem]{Corollary}
\theorembodyfont{\normalfont}
\newtheorem{definition}[maintheorem]{Definition}

\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfill\enskip\mbox{$\square$}\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\newcommand{\Q}{\mathbb Q}
\newcommand{\D}{\mathrm{d}}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\renewcommand{\subsectionmark}[1]{}

\tcbset{gi definition/.style={enhanced,breakable,lines before break=12,
  frame hidden,boxrule=0pt,sharp corners,colback=Accent!7,
  borderline west={1.2pt}{0pt}{Accent!68},
  boxsep=0pt,left=10pt,right=10pt,top=7pt,bottom=7pt,
  before skip=9pt,after skip=9pt,parbox=false}}
\tcolorboxenvironment{definition}{gi definition}
\makeatletter
\renewcommand{\maketitle}{%
  \begingroup
    \centering
    \vspace*{.012\textheight}%
    {\color{Ink}\fontsize{25}{30}\selectfont\bfseries\@title\par}
    \vspace{8pt}
    {\color{Accent}\rule{4em}{.7pt}\par}
    \vspace{9pt}
    {\@author\par}
    \vspace{8pt}{\@date\par}
    \vspace{18pt}
    \begin{minipage}{.90\textwidth}
      {\centering\large\bfseries\color{Ink}Abstract\par}
      \medskip
      Let $f$ be a nonzero multivariate polynomial of individual degree $d$,
and let $s=\sigma(f)$ be the number of its nonzero terms.
Over any field of characteristic $p>0$, every factor $g$ of $f$
satisfies $\sigma(g)\Le s^{d^{4\ln p}}$, a bound polynomial in $s$
for fixed $p$ and $d$ and independent of the number of variables.
If $f$ has integer coefficients, every complex factor $g$ satisfies
$\sigma(g)\Le s^d\norm{f}_\infty^2$, where $\norm{f}_\infty$ is the
maximum absolute value of a coefficient of $f$.

      \medskip
      {\raggedright\noindent\textbf{\color{Accent}Keywords}\quad\PaperKeywords.\par}
    \end{minipage}\par
    \vspace{10pt}
  \endgroup}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.45ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.65ex \@plus -.85ex \@minus -.2ex}{1.15ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{Ink}}}
\renewcommand{\@makecaption}[2]{%
  \vskip\abovecaptionskip
  \begingroup
    \small
    \setbox\@tempboxa\hbox{\textbf{\color{Ink}#1.}\enspace #2}%
    \ifdim\wd\@tempboxa>\hsize
      \noindent\textbf{\color{Ink}#1.}\enspace #2\par
    \else
      \global\@minipagefalse
      \hbox to\hsize{\hfil\box\@tempboxa\hfil}%
    \fi
  \endgroup
  \vskip\belowcaptionskip}
\makeatother

\title{Sparsity of Factors of\\Multivariate Polynomials}
\author{Xuda Ye}
\affil{Department of Mathematics, Purdue University}
\date{\today}

\begin{document}
\linespread{1.065}\selectfont
\thispagestyle{empty}
\maketitle
\pagestyle{fancy}

\section{Introduction}
Because terms can cancel in a product, even a sparse polynomial
may have factors with many terms. The \emph{sparsity} $\sigma(P)$
of a polynomial $P$ is the number of its nonzero terms after
like monomials have been collected. For a nonzero polynomial
$f$ in $X_1,\ldots,X_n$ over a field, write
\begin{equation*}
           s=\sigma(f),\qquad d=\max_{1\Le i\Le n}\deg_{X_i}f.
\end{equation*}
The \emph{individual degree} $d$ of $f$ is the largest exponent
of any single variable in a nonzero term of $f$. For example,
$X_1^4X_2^3+X_1X_2+1$ has $s=3$ and $d=4$, but total degree $7$.
For fixed $d\Ge1$, the number $(d+1)^n$ of possible monomials
grows exponentially with $n$. The sparse representation lists the
coefficient and exponent vector of each of the $s$ terms that occur.

For $d\Ge2$, the geometric series example of \citet{GK85},
also given in \citet[Example~4.6]{BSV20}, takes the form
\begin{equation*}
       f=\prod_{i=1}^n(X_i^d-1),\qquad
       g=\prod_{i=1}^n(1+X_i+\cdots+X_i^{d-1}).
\end{equation*}
Over every field, $g$ divides $f$, with $s=2^n$ and
$\sigma(g)=d^n=s^{\log_2 d}$. Thus the exponent in a bound of
the form $\sigma(g)\Le s^c$ must grow with $d$.

\citet[Conjecture~39]{Vol17} proposed the bound
$\sigma(g)\Le s^{\nu(d)}$ with $\nu$ independent of $n$.
Conjecture~3 of \citet{BV22} asks whether $\nu(d)=d^C$
suffices over all fields for an absolute constant $C$.
We study fields of prime characteristic and polynomials over $\Q$.
In the latter case we scale the polynomial to have integer
coefficients and allow factors over $\mathbb C$.

\subsection{Main results}
For each prime $p$, we can take $\nu(d)=d^{4\ln p}$ over every
field of characteristic $p$.

\begin{maintheorem}\label{thm:positive}
Let $K$ be a field of characteristic $p>0$ and let
$0\ne f\in K[X_1,\ldots,X_n]$ have sparsity $s=\sigma(f)$ and
individual degree $d$. Every factor $g$ of $f$ over $K$ satisfies
\begin{equation*}
                         \sigma(g)\Le s^{d^{4\ln p}}.
\end{equation*}
\end{maintheorem}

The exponent in Theorem~\ref{thm:positive} depends on the
characteristic. For integer input we obtain a bound over $\mathbb C$
by taking the size of the coefficients into account.

\begin{maintheorem}\label{thm:integer}
Let $0\ne f\in\mathbb Z[X_1,\ldots,X_n]$ have sparsity $s=\sigma(f)$
and individual degree $d$. Let $\norm{f}_\infty$ be the maximum
absolute value of a coefficient of $f$. Every factor $g$ of $f$ over $\mathbb C$ satisfies
\begin{equation*}
                         \sigma(g)\Le s^d\norm{f}_\infty^2.
\end{equation*}
\end{maintheorem}

Theorem~\ref{thm:integer} applies in particular to factors over
$\mathbb Z$ and $\Q$. For fixed $d$, it gives a polynomial bound
in $s$ whenever $\norm{f}_\infty$ is polynomially bounded in $s$.
If every nonzero coefficient of $f$ is $1$ or $-1$, every complex
factor has at most $s^d$ terms.

The running time of the sparse factorization algorithm of
\citet{GK85} depends on the number of terms in the output factors.
Given suitable evaluations of $g$, sparse interpolation can recover
$g$ using a bound on $\sigma(g)$ and the total degree bound
$\deg g\Le nd$ \citep[Lemma~2.5]{BSV20}. Over a small field, enough
evaluation points may be available only in an extension field.
The bound in Theorem~\ref{thm:positive} remains polynomial in $s$ for
fixed $p$ and $d$ over every such extension.

\subsection{Related work}
Table~\ref{tab:comparison} compares bounds on $\sigma(g)$ for a
factorization $0\ne f=gh$. The \emph{support} $E(P)$ of a polynomial
$P$ is the set of exponent vectors of its nonzero terms. Thus
$\sigma(g)=|E(g)|$. The \emph{Newton polytope} of $P$ is the convex
hull of $E(P)$. We call it symmetric if every coordinate permutation
preserves it.

\begin{table}[!ht]
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\textbf{Field} & \textbf{Hypothesis} & \textbf{Bound on $\sigma(g)$} & \textbf{Source}\\
\midrule
Any & $d\Le2$ & $s$ & \citet{Vol17}\\
Any & $n\Ge2$ & $s^{O(d^2\log n)}$ & \citet{BSV20}\\
Any & $s\Ge2$ & $s^{O(d^2\log s)}$ & Corollary~\ref{cor:projection}\\
Any & $h$ multilinear & $s^{O(d\log s)}$ & \citet{BV22}\\
Any & $f$ or $g$ has a symmetric Newton polytope, $d\Ge2$ & $s^{O(d^2\log d)}$ & \citet{BS22}\\
Any & $f$ or $g$ has a symmetric Newton polytope & $(d+1)s^{O(d)}$ & \citet{BHS26}\\
\midrule
Char.~$p>0$ & No further assumptions & $s^{d^{4\ln p}}$ & Theorem~\ref{thm:positive}\\
$\mathbb C$ & $f$ has integer coefficients & $s^d\norm{f}_\infty^2$ & Theorem~\ref{thm:integer}\\
\bottomrule
\end{tabular*}
\caption{Upper bounds for the sparsity of a factor of an $s$-term polynomial of individual degree $d$.}
\label{tab:comparison}
\end{table}

\Needspace{4\baselineskip}
Over arbitrary fields, \citet[Theorems~4.1 and~4.2]{BSV20} bound
$\sigma(g)$ by counting lattice points in the Newton polytope of $g$.
The Newton polytope of $f$ contains a translate of the support of $g$
\citep[Observation~4.7]{BS22} and has dimension at most $s-1$.
Projecting it onto suitably chosen coordinates removes the dependence
on $n$ (Corollary~\ref{cor:projection}). For fixed $d$, the resulting
bound is quasipolynomial in $s$. If the Newton polytope of $f$ or $g$
is symmetric, a polynomial bound is known \citep{BS22,BHS26}.

\FloatBarrier
In characteristic zero, $\sigma(g)$ can be as large as
$s^{\Omega(d^{1/3}/\log d)}$ \citep[Theorem~1.3]{BHS26}.
No bound of the form $\sigma(g)\Le s^{o(d)}$ holds uniformly over
all fields. To see this, take $d=p$ in characteristic $p$ and
consider the example of \citet[Example~4.7]{BSV20},
\begin{equation*}
 f=(X_1+\cdots+X_n)^p=\sum_{i=1}^n X_i^p,\qquad
 g=(X_1+\cdots+X_n)^{p-1}.
\end{equation*}
All multinomial coefficients of degree $p-1$ are nonzero modulo $p$,
so $s=n$ and $\sigma(g)=\binom{n+p-2}{p-1}$. For each prime $p$,
$\log_s\sigma(g)$ tends to $p-1$ as $n$ tends to infinity.

\subsection{Proof overview}
By Ostrowski's product formula \citep[Proposition~3.3]{BSV20},
the Newton polytope of $f=gh$ is the convex hull of the sumset
$E(g)+E(h)$. For Theorem~\ref{thm:positive} we count the distinct
sums $\mathbf a+\mathbf b$ with $\mathbf a\in E(g)$ and $\mathbf b\in E(h)$,
including those whose coefficients cancel in $f$. We group the terms of each factor by their exponent vectors
modulo powers of $p$. Using the Frobenius map, we cover the supports
of the resulting products by axis-parallel boxes in $\mathbb R^n$.
If each side is shorter than the modulus, such a box contains at most
one integer vector in each residue class. For small $p$ we apply
this observation at successive moduli. For large $p$ we keep the
modulus fixed and repeatedly halve the powers of $g$ and $h$.
This gives a binary tree in which integer carries at the internal
nodes add up to the desired sum.

For Theorem~\ref{thm:integer} we need to isolate one coefficient
of $h$. For multilinear $h$, \citet[Theorem~4]{BV22} use a
projection that singles out one monomial of $h$. We allow arbitrary
$h$ and choose each restriction by counting terms of the product.
At each step we choose the first variable whose exponent varies
among the remaining terms of $h$. We compare the numbers of terms
at the lowest and highest powers of this variable in the current
product. We retain the endpoint with fewer terms, choosing the
lower endpoint in a tie, and restrict both factors accordingly.
Each step at least halves the sparsity of the product, so at most
$\log_2 s$ steps isolate a term of $h$.

These restricted products select the term. To estimate the norm
we multiply each successive restriction of $h$ by the original $g$.
We adapt the circle argument of
\citet[equations~(3.1)--(3.2)]{Pritsker01} for the uniform norm.
For $d\Ge5$, we take the roots of $z^{d+1}=1$ as centers. A weighted arithmetic--geometric mean inequality
combines the logarithmic means on these circles, and orthogonality
recovers the coefficient norm. For $1\Le d\Le4$, we estimate the
coefficients directly. In both cases each step increases the squared coefficient
norm by a factor of at most $2^{d-1}$.
Let $h_{\mathbf b}$ be the coefficient of the isolated term of $h$.
Dedekind's Prague theorem \citep[Satz~V]{Dedekind1892} implies that
$h_{\mathbf b}g$ has algebraic integer coefficients. The supports
$E(f)$ and $E(h)$ determine $\mathbf b$, so the norm bound holds
for every conjugate of $h_{\mathbf b}g$. Averaging over the
conjugates proves Theorem~\ref{thm:integer}.

The paper is organized as follows.
Section~\ref{sec:layers} treats small primes by residue classes.
Section~\ref{sec:carries} completes the proof of
Theorem~\ref{thm:positive} by binary subdivision.
Section~\ref{sec:coefficients} proves the coefficient norm estimate
and Theorem~\ref{thm:integer}.
Section~\ref{sec:conclusion} summarizes the results and future directions. Appendix~\ref{app:projection}
gives the coordinate projection argument.

\Needspace{10\baselineskip}
\section{Exponent sums and residue classes}\label{sec:layers}
Cancellation in $f=gh$ can hide many of the monomials arising
in the product. To bound $\sigma(g)$, we count the distinct sums
of exponent vectors before cancellation. Let $K$ be a field and
let $0\ne f=gh$ in $K[X_1,\ldots,X_n]$. Write $s=\sigma(f)$
and let $d$ be the individual degree of $f$.

Let $\mathbf X=(X_1,\ldots,X_n)$ denote the vector of variables.
For an exponent vector $\mathbf a=(a_1,\ldots,a_n)\in\mathbb Z_{\Ge0}^n$,
write $\mathbf X^{\mathbf a}=X_1^{a_1}\cdots X_n^{a_n}$. For a polynomial $P$,
let $P_{\mathbf a}=[\mathbf X^{\mathbf a}]P\in K$ be the coefficient of
this monomial, with $P_{\mathbf a}=0$ if the monomial is absent.
The support and sparsity of $P$ are
\begin{equation*}
 E(P)=\{\mathbf a\in\mathbb Z_{\Ge0}^n:P_{\mathbf a}\ne0\},
 \qquad \sigma(P)=|E(P)|.
\end{equation*}
Multiplying the terms of $g$ and $h$ indexed by $\mathbf a\in E(g)$
and $\mathbf b\in E(h)$ gives
$g_{\mathbf a}h_{\mathbf b}\mathbf X^{\mathbf a+\mathbf b}$.
Addition is coordinatewise, so $c_i=a_i+b_i$ for
$\mathbf c=\mathbf a+\mathbf b$. For each $\mathbf c\in\mathbb Z_{\Ge0}^n$,
collecting all pairs with sum $\mathbf c$ gives
\begin{equation*}
 f_{\mathbf c}=[\mathbf X^{\mathbf c}]f
 =\sum_{\substack{\mathbf a\in E(g),\ \mathbf b\in E(h)\\
                   \mathbf a+\mathbf b=\mathbf c}}
       g_{\mathbf a}h_{\mathbf b}.
\end{equation*}
We count each $\mathbf c$ with at least one contributing pair
exactly once, even if $f_{\mathbf c}=0$. These vectors form the
\emph{sumset} $E(g)+E(h)$. Since degrees add in each variable,
\begin{equation*}
 E(f)\subseteq E(g)+E(h)=\{\mathbf a+\mathbf b:\mathbf a\in E(g),\ \mathbf b\in E(h)\}
 \subseteq [0,d]^n.
\end{equation*}
For example, the product $(1+X_1)(1-X_1)$ gives four pairs of
terms and three distinct monomials, $1,X_1,X_1^2$. The two
contributions to $X_1$ cancel, leaving $f=1-X_1^2$. Thus $|E(g)+E(h)|=3$
and $s=2$. The vector $(1,0,\ldots,0)$ belongs to $E(g)+E(h)$ but not to $E(f)$.

\subsection{Counting sums of exponent vectors}
Fixing any $\mathbf b\in E(h)$ gives an injection
$\mathbf a\mapsto\mathbf a+\mathbf b$ from $E(g)$ to $E(g)+E(h)$.
Thus a bound on $|E(g)+E(h)|$ bounds $\sigma(g)$. We can in fact
control the two factor sparsities simultaneously.
Order the vectors lexicographically, comparing them at the first
coordinate where they differ. First hold $\mathbf b$ at the least
element of $E(h)$ and let $\mathbf a$ run through $E(g)$ in increasing
order. Then hold $\mathbf a$ at the greatest element of $E(g)$ and
let $\mathbf b$ run through the rest of $E(h)$ in increasing order.
The sums $\mathbf a+\mathbf b$ increase strictly throughout, so
\begin{equation}\label{eq:sumset}
               \sigma(g)+\sigma(h)-1\Le |E(g)+E(h)|.
\end{equation}

We cover $E(g)+E(h)$ by axis-parallel boxes in $\mathbb R^n$.
If every side of such a box has length less than one,
the box contains at most one point of $\mathbb Z^n$. The number
of boxes in such a cover therefore bounds the number of sums.

\begin{definition}
For $l_i,u_i\in\mathbb R$ with $l_i\Le u_i$ $(1\Le i\Le n)$,
define the \emph{axis-parallel box}
\begin{equation*}
 I=\prod_{i=1}^n [l_i,u_i]
   =\{\mathbf y\in\mathbb R^n:l_i\Le y_i\Le u_i\text{ for }1\Le i\Le n\}.
\end{equation*}
Its \emph{width} is $\max_{1\Le i\Le n}(u_i-l_i)$. Boxes
$I_1,\ldots,I_m$ \emph{cover} a set $U\subseteq\mathbb R^n$ if
$U\subseteq I_1\cup\cdots\cup I_m$.
\end{definition}

The support $E(f)$ of $f$ consists of $s$ points and hence is
covered by $s$ singleton boxes of width zero. The single box
$[0,d]^n$ of width $d$ covers $E(g)+E(h)$. We will combine these
two covers to obtain narrower boxes for the sumset.

For sets $U,V\subseteq\mathbb R^n$ and a scalar $\lambda\in\mathbb R$,
write $U+V=\{\mathbf u+\mathbf v:\mathbf u\in U,\ \mathbf v\in V\}$
and $\lambda\cdot U=\{\lambda\mathbf u:\mathbf u\in U\}$.
Suppose $m_1$ boxes of width at most $w_1$ cover $U$ and $m_2$
boxes of width at most $w_2$ cover $V$. Adding one box from each
cover gives at most $m_1m_2$ boxes covering $U+V$, each of width
at most $w_1+w_2$. Indeed, in each coordinate the sum of two
intervals has length equal to the sum of their lengths. Scaling
the first cover by $\lambda$ gives a cover of $\lambda\cdot U$
by at most $m_1$ boxes of width at most $|\lambda|w_1$.

For $d=0$ all three supports consist of the zero vector.
For $d=1,2$ we can recover each sum over any field by examining
one coordinate at a time.

\begin{lemma}\label{lem:low}
For $d=1$ we have $E(g)+E(h)=E(f)$. For $d=2$ we have
$|E(g)+E(h)|\Le s^2$.
\end{lemma}
\begin{proof}
If $d=1$, each variable occurs in at most one factor, so every sum
has a unique representation. Now suppose $d=2$ and fix
$\mathbf c=\mathbf a+\mathbf b$ with $\mathbf a\in E(g)$ and
$\mathbf b\in E(h)$. In coordinate $i$, either one factor is
independent of $X_i$ or both factors have degree one in $X_i$.
In the first case the exponent in the factor independent of $X_i$
is zero and the other exponent equals $c_i$. In the second case $c_i=0$ forces both
exponents to be zero and $c_i=2$ forces both to be one.

In every coordinate where the pair is forced, retain in $g$
only terms with exponent $a_i$ and in $h$ only terms with
exponent $b_i$. Any contribution to the product at these fixed
sums must come from the retained terms. Thus every nonzero
coefficient of the restricted product is unchanged in $f$.

In each remaining coordinate the two exponents are binary and
$c_i=1$. Among the exponent vectors of the retained terms of $h$,
choose $\mathbf b'$ agreeing with $\mathbf a$ in as many
coordinates as possible.
Any other representation of $\mathbf a+\mathbf b'$ would swap
the two bits in some coordinates where they differ. The new
second summand would agree with $\mathbf a$ more often, a
contradiction. Hence the coefficient of $f$ at
$\mathbf y=\mathbf a+\mathbf b'$ is a single nonzero product.
Interchanging the factors gives $\mathbf z=\mathbf a'+\mathbf b$
in $E(f)$ as well. In every fixed coordinate $y_i=z_i=c_i$.
In each remaining coordinate $a_i$ and $b_i$ are complementary
bits, so one of $y_i,z_i$ is at most one and the other is at
least one. In both cases
\begin{equation*}
             c_i=\mathrm{median}(y_i,z_i,1)\qquad(1\Le i\Le n).
\end{equation*}
The coordinatewise median defines a map from $E(f)\times E(f)$
to $\mathbb Z^n$ whose image contains $E(g)+E(h)$. Its domain has
$s^2$ elements, which proves the bound.
\end{proof}

\subsection{Products of slices}
In Lemma~\ref{lem:low}, only $1$ can arise in two ways in a given
coordinate. When the two degrees are $2$ and $1$, both $1$ and
$2$ can arise twice. To separate these contributions, we group the
exponent vectors by their residues modulo $q\Ge1$ in each coordinate.

\begin{definition}
Fix $P\in K[X_1,\ldots,X_n]$, an integer $q\Ge1$ and a residue vector
$\boldsymbol\rho\in(\mathbb Z/q\mathbb Z)^n$.
The \emph{slice} of $P$ at $\boldsymbol\rho$ modulo $q$ is the sum
of all terms in this residue class,
\begin{equation*}
 P\langle\boldsymbol\rho;q\rangle=
 \sum_{\substack{\mathbf a\in E(P)\\
                 \mathbf a\equiv\boldsymbol\rho\pmod q}}
        P_{\mathbf a}\mathbf X^{\mathbf a}.
\end{equation*}
\end{definition}

The congruence means $a_i\equiv\rho_i\pmod q$ for every $i$.
Here $P_{\mathbf a}$ is a scalar and $P\langle\boldsymbol\rho;q\rangle$
is a polynomial with the original exponents. For example, modulo
$2$ the slice of $1+X_1+X_1^3$ at $(1,0,\ldots,0)$ is
$X_1+X_1^3$. The sum of all $q^n$ slices is $P$, with empty
slices contributing zero.

Let $P,Q\in K[X_1,\ldots,X_n]$. Take $\mathbf a\in E(P)$ and
$\mathbf b\in E(Q)$ and write
$\boldsymbol\rho,\boldsymbol\tau$ for their residues.
Both slices contain a term, so their product
$P\langle\boldsymbol\rho;q\rangle Q\langle\boldsymbol\tau;q\rangle$ is nonzero.
Every exponent in its support has residue
$\boldsymbol\rho+\boldsymbol\tau$ modulo $q$, even if the term
at $\mathbf a+\mathbf b$ cancels.

For $\mathbf c\equiv\boldsymbol\rho+\boldsymbol\tau\pmod q$ we have
\begin{equation*}
 [\mathbf X^{\mathbf c}]\bigl(P\langle\boldsymbol\rho;q\rangle Q\langle\boldsymbol\tau;q\rangle\bigr)
 =[\mathbf X^{\mathbf c}]\bigl(P\langle\boldsymbol\rho;q\rangle Q\bigr).
\end{equation*}
Indeed, subtracting the first exponent vector from $\mathbf c$
forces the residue of the second. In a product of any number
of slices the same argument lets us remove one slice restriction
at the specified coefficient. We will use this fact to relate
products at different moduli.

\begin{lemma}\label{lem:separation}
Suppose $PQ\ne0$ and $\deg_{X_i}P+\deg_{X_i}Q<2q$ for every $i$.
For slices modulo $q$,
\begin{equation*}
   \bigcup_{\boldsymbol\rho,\boldsymbol\tau}
   E\bigl(P\langle\boldsymbol\rho;q\rangle Q\langle\boldsymbol\tau;q\rangle\bigr)=E(P)+E(Q).
\end{equation*}
\end{lemma}
\begin{proof}
The left side is contained in the right side by multiplication.
Conversely, choose $\mathbf a\in E(P)$ and $\mathbf b\in E(Q)$
and take the slices containing their terms. In each coordinate
at least one of the two degrees is less than $q$. The corresponding
residue specifies that exponent, and the sum specifies the other.
Hence only this pair contributes to the coefficient at
$\mathbf a+\mathbf b$ in the product of the two slices. Its
contribution $P_{\mathbf a}Q_{\mathbf b}$ is nonzero.
\end{proof}

From now until the end of the proof of Theorem~\ref{thm:positive},
$K$ has characteristic $p>0$. For $U\subseteq\mathbb Z^n$ and
an integer $r\Ge1$, define the \emph{iterated sumset} by
\begin{equation*}
 rU=\{\mathbf u_1+\cdots+\mathbf u_r:\mathbf u_1,\ldots,\mathbf u_r\in U\}.
\end{equation*}
The summands are chosen independently and may repeat. Set $0U=\{\mathbf0\}$. In the \emph{dilation} $r\cdot U$, one vector
is multiplied by $r$. For a power $q$ of $p$, the Frobenius identity gives
\begin{equation*}
 P^q=\sum_{\mathbf a\in E(P)}P_{\mathbf a}^q\mathbf X^{q\mathbf a},
 \qquad E(P^q)=q\cdot E(P).
\end{equation*}

As we refine the modulus, fewer terms can cancel within each
product of slices. We count the exponent vectors in these products
one level at a time.

\begin{definition}
At \emph{level} $j\Ge0$ the modulus is $p^j$. Let $\mathsf{U}_j$ consist
of all exponent vectors that occur in at least one product of
a slice of $g$ and a slice of $h$ at that level. Explicitly,
\begin{equation}\label{eq:layers}
 \mathsf{U}_j=\bigcup_{\boldsymbol\rho,\boldsymbol\tau}
 E\bigl(g\langle\boldsymbol\rho;p^j\rangle h\langle\boldsymbol\tau;p^j\rangle\bigr).
\end{equation}
Here both residue vectors range independently over $(\mathbb Z/p^j\mathbb Z)^n$.
\end{definition}

At level zero there is one slice per factor, so $\mathsf{U}_0=E(f)$.
Each product at level $j-1$ is a sum of products at level $j$.
By Lemma~\ref{lem:separation}, for any $J\Ge1$ with $2p^J>d$ we have
\begin{equation*}
 E(f)=\mathsf{U}_0\subseteq \mathsf{U}_1\subseteq\cdots\subseteq \mathsf{U}_J=E(g)+E(h).
\end{equation*}
Although a given sum may be absent from $\mathsf{U}_j$, its
residue modulo $p^j$ is always represented there.

\begin{lemma}\label{lem:recover}
Let $J\Ge1$ satisfy $2p^J>d$. For $1\Le j\Le J$, suppose that
$m_j$ boxes of width less than $p^{j-1}$ cover $\mathsf{U}_j$
in \eqref{eq:layers}. Then
\begin{equation*}
                 |E(g)+E(h)|\Le\prod_{j=1}^J m_j.
\end{equation*}
\end{lemma}
\begin{proof}
For $\mathbf a\in E(g)$ and $\mathbf b\in E(h)$, the slices
containing the corresponding terms have nonzero product.
At level $j-1$ every exponent vector of this product is congruent
to $\mathbf a+\mathbf b$ modulo $p^{j-1}$. Thus every residue
represented in $\mathsf{U}_j$ modulo $p^{j-1}$ already occurs in
$\mathsf{U}_{j-1}$.

Each box at level $j$ contains at most one integer vector of
each such residue, since two distinct ones differ by at least
$p^{j-1}$ in some coordinate. Hence $|\mathsf{U}_1|\Le m_1$
and $|\mathsf{U}_j|\Le m_j|\mathsf{U}_{j-1}|$ for $2\Le j\Le J$.
Multiplying these bounds proves the claim.
\end{proof}

\subsection{Grouping Frobenius powers}
By Lemma~\ref{lem:recover} we need an upper bound on the number
of boxes of width less than $p^{j-1}$ required to cover each $\mathsf{U}_j$.
For $\mathsf{U}_0=E(f)$ we have $s$ singleton boxes. To use this cover at higher
levels, we express $p$ times a vector of $\mathsf{U}_j$ as a sum involving
vectors from $\mathsf{U}_{j-1}$ and then divide by $p$.

Consider $p=2$ and $j\Ge1$. Let $P,Q$ be slices of
$g,h$ modulo $2^{j-1}$, and take slices of $P,Q$ modulo $2^j$.
If $\mathbf c$ occurs in $P\langle\boldsymbol\rho;2^j\rangle Q\langle\boldsymbol\tau;2^j\rangle$,
it occurs in $P\langle\boldsymbol\rho;2^j\rangle Q$. After squaring, $Q^2$ has
a single residue modulo $2^j$. At $2\mathbf c$ we may therefore
remove the restriction on one copy of $P\langle\boldsymbol\rho;2^j\rangle$.
This leaves a nonzero coefficient at $2\mathbf c$ in
$\bigl(P\langle\boldsymbol\rho;2^j\rangle Q\bigr)(PQ)$. Expanding the first
$Q$ into slices modulo $2^j$ gives
\begin{equation*}
                      2\cdot \mathsf{U}_j\subseteq \mathsf{U}_j+\mathsf{U}_{j-1}.
\end{equation*}
At level $j=1$ we have $\mathsf{U}_0=E(f)$. If $m$ boxes of width at most
$w$ cover $\mathsf{U}_1$, the inclusion gives a cover of $\mathsf{U}_1$ by at most
$sm$ boxes of width at most $w/2$. For each box $I$ of the old
cover and each $\mathbf z\in E(f)$ take the box
$\{(\mathbf y+\mathbf z)/2:\mathbf y\in I\}$. Starting with
$[0,d]^n$, after $t$ steps we have at most $s^t$ boxes of width
$d/2^t$.

Figure~\ref{fig:boxes} illustrates the argument over $\mathbb F_2$.
Take $g=(1+X_1+X_1^2)(1+X_2+X_2^2)$ and $h=(1+X_1)(1+X_2)$.
Then $f=(1+X_1^3)(1+X_2^3)$, so $E(f)=\{0,3\}^2$ and $s=4$.
Since $d=3<2\cdot2$, Lemma~\ref{lem:separation} gives
$\mathsf{U}_1=E(g)+E(h)=\{0,1,2,3\}^2$. After two steps each of the
sixteen boxes contains exactly one of the sixteen sums.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.02cm,y=1.02cm,font=\small]
\foreach \offset/\step/\countboxes/\wid/\a/\b in
  {0/3/1/3/0/0,5/1.5/4/{3/2}/0/1.5,10/.75/16/{3/4}/.75/1.5}{
  \begin{scope}[shift={(\offset,0)}]
    \fill[Accent!15] (\a,\b) rectangle ++(\step,\step);
    \draw[Ink!75,step=\step*1.02cm,line width=.5pt] (0,0) grid (3,3);
    \draw[Accent,line width=1pt] (\a,\b) rectangle ++(\step,\step);
    \foreach \i in {0,...,3}{
      \node[below] at (\i,-.04) {$\i$};
      \node[left] at (-.04,\i) {$\i$};
      \foreach \j in {0,...,3}
        \fill[Ink] (\i,\j) circle[radius=1.45pt];
    }
    \fill[Accent] (1,2) circle[radius=2.5pt];
    \node[above] at (1.5,3.13)
      {$\countboxes$ \ifnum\countboxes=1 box\else boxes\fi, width $\wid$};
  \end{scope}
}
\end{tikzpicture}
\caption{Covers of $\mathsf{U}_1=\{0,1,2,3\}^2$ after zero, one and two steps.
Shading marks the box containing $(1,2)$.}
\label{fig:boxes}
\end{figure}
\FloatBarrier

For any prime the same argument gives $p-1$ summands at level $j$
and one at level $j-1$. For $p=2,3$ we use these summands directly.
For $p=5,7,11$ we group factors before adding their supports.
This reduces the number of independent choices of boxes.

\begin{definition}
Fix an integer $j\Ge1$. The \emph{sets of exponents at level $j$}
in Table~\ref{tab:products} are defined as follows.
Choose nonzero slices
$P=g\langle\boldsymbol\alpha;p^{j-1}\rangle$ and
$Q=h\langle\boldsymbol\beta;p^{j-1}\rangle$,
allowing $g$ and $h$ to exchange roles.
Each set is the union of the supports of the indicated product over
all such pairs $(P,Q)$ and all independent choices of the displayed
residues in $(\mathbb Z/p^j\mathbb Z)^n$.
The index $b$ in $\mathsf{C}_{j,b}$ is a positive integer.
\end{definition}

For example, $(P^2)\langle\boldsymbol\rho;p^j\rangle$
means that we square $P$ before selecting the terms of residue
$\boldsymbol\rho$. All vectors in $E(P)$ agree modulo $p^{j-1}$, so all vectors in
$E(P^p)$ have the same residue $\boldsymbol\delta$ modulo $p^j$.
For any integer $k\Ge0$ this gives
\begin{equation*}
 (P^{p+k})\langle\boldsymbol\rho;p^j\rangle
     =P^p(P^k)\langle\boldsymbol\rho-\boldsymbol\delta;p^j\rangle.
\end{equation*}
Indeed, a term of $P^k$ contributes to the prescribed residue
precisely when its exponent vector has residue $\boldsymbol\rho-\boldsymbol\delta$.
The same identity holds for $Q$ with its own residue.

We use $\mathsf{Z}_j$ only for $p=5$, when $Q^5$
already has a single residue, and $\mathsf{R}_j$ only for $p=11$.
The number $L$ counts the copies of $P$ and separately
the copies of $Q$. Since $\deg_{X_i}P+\deg_{X_i}Q\Le d$, every
vector in that row belongs to $[0,Ld]^n$.

\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{clc}
\toprule
\textbf{Set}&\textbf{Product}&$L$\\
\midrule
$\mathsf{U}_j$ & $P\langle\boldsymbol\rho;p^j\rangle Q\langle\boldsymbol\tau;p^j\rangle$ & $1$\\
$\mathsf{C}_{j,b}$ & $(P^{2b})\langle\boldsymbol\rho;p^j\rangle(Q^b)\langle\boldsymbol\tau;p^j\rangle(Q^b)\langle\boldsymbol\eta;p^j\rangle$ & $2b$\\
$\mathsf{Z}_j$ & $(P^2)\langle\boldsymbol\rho;p^j\rangle(P^2)\langle\boldsymbol\tau;p^j\rangle P\langle\boldsymbol\eta;p^j\rangle Q^5$ & $5$\\
$\mathsf{R}_j$ & $(P^{12})\langle\boldsymbol\rho;p^j\rangle(Q^4)\langle\boldsymbol\tau;p^j\rangle(Q^4)\langle\boldsymbol\eta;p^j\rangle(Q^4)\langle\boldsymbol\xi;p^j\rangle$ & $12$\\
$\mathsf{U}_{j-1}$ & $PQ$ & $1$\\
\bottomrule
\end{tabular}
\caption{Products at level $j$. Each product uses $L$ copies of $P$ and $L$ copies of $Q$.}
\label{tab:products}
\end{table}

The next lemma gives the decompositions we iterate. For example,
the second row of Table~\ref{tab:groups}, with $p=5$, says that for
each $\mathbf c\in\mathsf{U}_j$
there exist $\mathbf y_1,\mathbf y_2\in \mathsf{C}_{j,1}$ and $\mathbf z\in \mathsf{U}_{j-1}$
such that $5\mathbf c=\mathbf y_1+\mathbf y_2+\mathbf z$.
The two vectors from $\mathsf{C}_{j,1}$ may be different.

\begin{lemma}\label{lem:groups}
Let $K$ be a field of characteristic $p\in\{2,3,5,7,11\}$,
let $g,h\in K[X_1,\ldots,X_n]$ satisfy $gh\ne0$, and fix an integer $j\Ge1$.
Form the sets in Table~\ref{tab:products} at level $j$.
For every row of Table~\ref{tab:groups} whose first column lists $p$,
the sets $\mathsf{Y}$ and $\mathsf{S}$ in the second and third
columns satisfy
\begin{equation*}
 p\cdot\mathsf{Y}=\{p\mathbf c:\mathbf c\in\mathsf{Y}\}
 \subseteq\mathsf{S}.
\end{equation*}
\end{lemma}
\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{ccl}
\toprule
$p$ & $\mathsf{Y}$ & $\mathsf{S}$\\
\midrule
$2,3$ & $\mathsf{U}_j$ & $(p-1)\mathsf{U}_j+\mathsf{U}_{j-1}$\\
$5,7,11$ & $\mathsf{U}_j$ & $((p-1)/2)\mathsf{C}_{j,1}+\mathsf{U}_{j-1}$\\
\midrule
$5$ & $\mathsf{C}_{j,1}$ & $2\mathsf{C}_{j,1}+\mathsf{Z}_j+\mathsf{U}_j$\\
$5$ & $\mathsf{Z}_j$ & $2\mathsf{Z}_j+\mathsf{C}_{j,1}+\mathsf{U}_j+2\mathsf{U}_{j-1}+2(p\cdot \mathsf{U}_{j-1})$\\
\midrule
$7$ & $\mathsf{C}_{j,1}$ & $4\mathsf{C}_{j,1}+\mathsf{C}_{j,2}+2\mathsf{U}_{j-1}$\\
$7$ & $\mathsf{C}_{j,2}$ & $3\mathsf{C}_{j,2}+2\mathsf{C}_{j,4}$\\
$7$ & $\mathsf{C}_{j,4}$ & $3\mathsf{C}_{j,4}+2\mathsf{C}_{j,1}+4(p\cdot \mathsf{U}_{j-1})$\\
\midrule
$11$ & $\mathsf{C}_{j,1}$ & $6\mathsf{C}_{j,1}+2\mathsf{C}_{j,2}+2\mathsf{U}_{j-1}$\\
$11$ & $\mathsf{C}_{j,2}$ & $5\mathsf{C}_{j,2}+2\mathsf{R}_j$\\
$11$ & $\mathsf{R}_j$ & $7\mathsf{R}_j+2\mathsf{C}_{j,1}+4(p\cdot \mathsf{U}_{j-1})$\\
\bottomrule
\end{tabular}
\caption{Sets $\mathsf{Y}$ and $\mathsf{S}$ in Lemma~\ref{lem:groups}, by prime.
An ordinary multiple denotes a sum of independent choices.
The dilation $p\cdot\mathsf{U}_{j-1}$ uses a single vector from $\mathsf{U}_{j-1}$.}
\label{tab:groups}
\end{table}
\FloatBarrier

\begin{proof}
Fix a prime and a row of Table~\ref{tab:groups}. For any vector
$\mathbf c$ in the set in the middle column, Table~\ref{tab:products}
gives a product of the indicated form with nonzero coefficient at
$\mathbf c$. At this coefficient one slice may be replaced by the
full power, since the other residues force its residue.
After taking the $p$th power, the coefficient at $p\mathbf c$
is nonzero by Frobenius. The unrestricted power now has only one
residue modulo $p^j$. Thus, at $p\mathbf c$, we may again replace
one slice by the full power.

In each identity below, a nonzero coefficient of the product on
the right requires a sum of exponent vectors from the indicated supports.
If a factor is expanded as a sum of slices, its nonzero coefficient
occurs in at least one summand. In particular $E(PQ)\subseteq \mathsf{U}_{j-1}$
and $E((PQ)^p)=p\cdot E(PQ)\subseteq p\cdot \mathsf{U}_{j-1}$.

For $\mathsf{U}_j$, put $T=P\langle\boldsymbol\rho;p^j\rangle$. Remove the restriction on
$Q$, then on one copy of $T$. We obtain
\begin{equation*}
                  T^{p-1}P Q^p=(TQ)^{p-1}(PQ).
\end{equation*}
Expanding $Q$ into slices shows that $E(TQ)\subseteq \mathsf{U}_j$. For
odd $p$, pair the copies of $TQ$. Expanding $Q^2$ into slices
gives $E(T^2Q^2)\subseteq \mathsf{C}_{j,1}$ with $P$ and $Q$ interchanged.

For $\mathsf{C}_{j,1}$, write $T=(P^2)\langle\boldsymbol\rho;p^j\rangle$ and
$W=Q\langle\boldsymbol\tau;p^j\rangle$. Remove the restriction on the other $Q$
slice and then on one copy of $T$.
For $p=5$ use
\begin{equation*}
 T^4 P^2 W^5 Q^5=(TW^2)^2(T^2P Q^5)(PW).
\end{equation*}
Here $E(TW^2)\subseteq \mathsf{C}_{j,1}$. Expanding $P$ into slices gives
$E(T^2PQ^5)\subseteq \mathsf{Z}_j$ and $E(PW)\subseteq \mathsf{U}_j$. This proves
the row $2\mathsf{C}_{j,1}+\mathsf{Z}_j+\mathsf{U}_j$.
For $p=7$ and $p=11$ the corresponding identity is
\begin{equation*}
 T^{p-1} P^2 W^p Q^p
  =(TW^2)^{(p-1)/2}(TWQ)(T^2Q^4)^{(p-3)/4}(PQ)^2.
\end{equation*}
Expanding $Q$ into slices gives $E(TWQ)\subseteq \mathsf{C}_{j,1}$. To see
that $E(T^2Q^4)\subseteq \mathsf{C}_{j,2}$, interchange $P$ and $Q$ in the
row for $\mathsf{C}_{j,2}$ and expand $Q^4$ into slices.

For $\mathsf{Z}_j$, take $T=(P^2)\langle\boldsymbol\rho;p^j\rangle$ and $W=P\langle\boldsymbol\eta;p^j\rangle$.
Remove the restriction on the other slice of $P^2$ and then
on one copy of $T$ to get
\begin{equation*}
 T^4 W^5 P^{12} Q^{25}=(T^2WQ^5)^2(W^2 Q^2)(WQ)(PQ)^{12}.
\end{equation*}
Here $E(T^2WQ^5)\subseteq \mathsf{Z}_j$. Expanding $Q^2$ into slices gives
$E(W^2Q^2)\subseteq \mathsf{C}_{j,1}$ with $P$ and $Q$ interchanged. Expanding $Q$
similarly gives $E(WQ)\subseteq \mathsf{U}_j$. Writing $(PQ)^{12}=(PQ)^2((PQ)^5)^2$
gives the remaining summands $2\mathsf{U}_{j-1}+2(5\cdot \mathsf{U}_{j-1})$.

For $\mathsf{C}_{j,b}$ with $(p,b)=(7,2),(7,4)$ or $(11,2)$, put $T=(P^{2b})\langle\boldsymbol\rho;p^j\rangle$ and
$W=(Q^b)\langle\boldsymbol\tau;p^j\rangle$. Remove the restriction only on the
other $Q^b$ slice.
All vectors in $E(Q^{pb})$ have the same residue modulo $p^j$.
Thus $WQ^{pb}$ is a single slice of $Q^{(p+1)b}$, and
\begin{equation*}
       (TWQ^b)^p=(TW^2)^{(p-1)/2}T^{(p+1)/2} (WQ^{pb}).
\end{equation*}
Split the last slice into a sum of products of two slices of
$Q^{(p+1)b/2}$ with the required residue sum. Use Table~\ref{tab:products}
with $P$ and $Q$ interchanged. For $p=7$, group
each of the two slices of $Q^{4b}$ with two of the four copies
of $T$. This gives two summands in $\mathsf{C}_{j,2b}$. When $b=4$, extract $Q^{14}$ from
the slice of $Q^{16}$ and $P^7$ from each copy of $T$. Each
product for $\mathsf{C}_{j,8}$ is then $(PQ)^{14}$ times a product for $\mathsf{C}_{j,1}$.
The two copies contribute $2\mathsf{C}_{j,1}+4(7\cdot \mathsf{U}_{j-1})$.
For $p=11$ and $b=2$, pairing each slice of $Q^{12}$
with $T^3$ gives two summands in $\mathsf{R}_j$.

Finally, for $\mathsf{R}_j$ write the first slice as $P^{11}T$ for a slice
$T$ of $P$. Denote the first two slices of $Q^4$ by $W,V$.
Remove the restriction on the third slice of $Q^4$ and then
on one copy of $V$. We have
\begin{equation*}
 T^{11}P^{121}W^{11}V^{10}Q^{48}
    =(P^{11}T)^7 W^{11} V^{10} (T^2Q^2)^2(PQ)^{44}.
\end{equation*}
Distribute the $21$ slices of $Q^4$ in triples among the seven
copies of $P^{11}T$ to obtain $7\mathsf{R}_j$. In each copy of $T^2Q^2$,
expanding $Q^2$ into slices gives $E(T^2Q^2)\subseteq \mathsf{C}_{j,1}$ with
$P$ and $Q$ interchanged.
The factor $(PQ)^{44}$ gives $4(11\cdot \mathsf{U}_{j-1})$.
\end{proof}

\subsection{Bounds on the number and width of the boxes}
We now iterate the inclusions in Table~\ref{tab:groups}. Each
step produces a cover by adding boxes and dividing their sum by
$p$. For a sum of boxes we add the bounds on their widths
and multiply the bounds on their numbers. We write the latter
bounds as $s^N$, so their exponents add.

Both $\mathsf{U}_{j-1}$ and $p\cdot\mathsf{U}_{j-1}$ require
one choice of a box. We divide the width by $p$ in the first
case. In the second, the dilation cancels this division.
One linear map describes both cases.

\begin{lemma}\label{lem:layers}
Let $p\in\{2,3,5,7,11\}$ and let $d_0$ be the corresponding
threshold in Table~\ref{tab:weights}. If $d\Ge d_0$, there is an
integer $N\Ge0$ such that
\begin{equation*}
         |E(g)+E(h)|\Le s^N,\qquad N+1\Le d^{4\ln p}.
\end{equation*}
\end{lemma}

\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clrrlrr@{}}
\toprule
$p$&\textbf{Order}&$\beta$&$r$&$\mathbf w^{\mathsf T}$&$d_0$&$t_0$\\
\midrule
$2$ & $\mathsf{U}_j,\mathsf{U}_{j-1}$ & $1.66$ & $2.75$ & $(1,0.62)$ & 2 & 3\\
$3$ & $\mathsf{U}_j,\mathsf{U}_{j-1}$ & $2.43$ & $4.30$ & $(1,0.42)$ & 2 & 3\\
$5$ & $\mathsf{U}_j,\mathsf{C}_{j,1},\mathsf{Z}_j,\mathsf{U}_{j-1}$ & $4$ & $6.40$ & $(1,1.875,2.75,0.25)$ & 3 & 6\\
$7$ & $\mathsf{U}_j,\mathsf{C}_{j,1},\mathsf{C}_{j,2},\mathsf{C}_{j,4},\mathsf{U}_{j-1}$ & $5.6$ & $7.75$ & $(1,1.8,2.45,3,0.18)$ & 6 & 9\\
$11$ & $\mathsf{U}_j,\mathsf{C}_{j,1},\mathsf{C}_{j,2},\mathsf{R}_j,\mathsf{U}_{j-1}$ & $8.77$ & $9.59$ & $(1,1.73,2.28,4.26,0.115)$ & 37 & 17\\
\bottomrule
\end{tabular*}
\caption{Weights, degree thresholds and iteration counts. All decimals are exact.}
\label{tab:weights}
\end{table}

\begin{proof}
Fix $p$ and use the order of sets in Table~\ref{tab:weights}.
There are $m=2$ sets for $p=2,3$, $m=4$ for $p=5$, and $m=5$
for $p=7,11$. At level $j\Ge1$ the first and last rows correspond to
$\mathsf{U}_j$ and $\mathsf{U}_{j-1}$, respectively. For each $t\Ge0$ we construct two
columns $\mathbf W_j(t),\mathbf N_j(t)\in\mathbb Z_{\Ge0}^m$.
After $t$ steps the set in row $i$ is covered by at most
$s^{\mathbf N_j(t)_i}$ boxes of width at most
$d\mathbf W_j(t)_i/p^t$.
Initially we use $[0,Ld]^n$ from Table~\ref{tab:products}, except
that we cover $\mathsf{U}_0=E(f)$ by $s$ singletons. Thus
\begin{equation*}
 (\mathbf W_j(0)_i,\mathbf N_j(0)_i)=
 \begin{cases}
   (0,1) & \text{if $i=m$ and $j=1$},\\
   (L,0) & \text{otherwise}.
 \end{cases}
\end{equation*}
At level zero we need only the first entries
$\mathbf W_0(t)_1=0$ and $\mathbf N_0(t)_1=1$ for all $t$.

Define a linear map $M:\mathbb R^m\times\mathbb R\to\mathbb R^m$
from Table~\ref{tab:groups}. To obtain row $i<m$ of $M(\mathbf x,y)$,
replace each ordinary summand by its entry in $\mathbf x$ and
each $p\cdot\mathsf{U}_{j-1}$ by $y$, and add with multiplicity.
In particular an ordinary $\mathsf{U}_{j-1}$ contributes $x_m$.
The last row is $y$, since we copy the first cover from level $j-1$.
For instance, when $p=2$ we have
$M(\mathbf x,y)=(x_1+x_2,y)^{\mathsf T}$.

By Lemma~\ref{lem:groups}, adding one box per summand and
dividing by $p$ gives the recurrences
\begin{equation}\label{eq:levelrec}
 \begin{aligned}
 \mathbf W_j(t+1)&=M\bigl(\mathbf W_j(t),p\mathbf W_{j-1}(t)_1\bigr),\\
 \mathbf N_j(t+1)&=M\bigl(\mathbf N_j(t),\mathbf N_{j-1}(t)_1\bigr).
 \end{aligned}
\end{equation}
Indeed, whenever we use the preceding level directly, the width
is unchanged. In units of $d/p^{t+1}$ its bound is therefore
$p\mathbf W_{j-1}(t)_1$. The number of choices is unchanged as well.

To apply Lemma~\ref{lem:recover}, we must keep the widths below
$p^{j-1}$ and multiply the numbers of boxes over the levels.
Put $\mathbf e=(1,\ldots,1,0)^{\mathsf T}\in\mathbb R^m$
and define, componentwise,
\begin{equation*}
 \mathbf W(t)=\max_{j\Ge1}p^{1-j}\mathbf W_j(t),\qquad
 \mathbf N(t)=\mathbf e+\sum_{j\Ge1}\mathbf N_j(t).
\end{equation*}
For $j>t+1$ all initial rows used in \eqref{eq:levelrec} lie above
level one. Hence $\mathbf W_j(t)$ is independent of $j$ there and
$\mathbf N_j(t)=\mathbf0$. It suffices to use levels through $t+2$.

We claim that
\begin{equation}\label{eq:envelopes}
 \begin{aligned}
 \mathbf W(t+1)&\Le M\bigl(\mathbf W(t),\mathbf W(t)_1\bigr),\\
 \mathbf N(t+1)&\Le M\bigl(\mathbf N(t),\mathbf N(t)_1\bigr).
 \end{aligned}
\end{equation}
For the first bound multiply the width update by $p^{1-j}$ and
use $p^{1-j}p=p^{1-(j-1)}$ and $\mathbf W_0(t)_1=0$.
For the second, the shift by one level gives
$\sum_{j\Ge1}\mathbf N_{j-1}(t)_1=\mathbf N(t)_1$.
The added column $\mathbf e$ accounts for this boundary term,
and $M(\mathbf e,0)\Ge\mathbf e$ since each row except the last
has an ordinary summand outside the last row. Summing the count
update proves the second bound.

Since $\mathbf w_1=1$, a bound $b\mathbf w$ on either column
gives the bound $bM(\mathbf w,1)$ at the next step by
\eqref{eq:envelopes}. For each prime, the weights and exponents
in Table~\ref{tab:weights} satisfy
\begin{equation}\label{eq:weights}
       M(\mathbf w,1)\Le\beta\mathbf w,\qquad
       \beta\Le(p/\beta)^r,\qquad r<4\ln p.
\end{equation}
For the second comparison raise both sides to the denominator of
$r$. For the last, the first $24$ terms of
$8\sum_{i\Ge0}x^{2i+1}/(2i+1)$ at $x=(p-1)/(p+1)$ already exceed
$r$. This series for $4\ln p$ follows by integrating the geometric
series for $1/(1-x^2)$.

The addition rule gives the initial bounds
\begin{equation}\label{eq:initial}
 \mathbf W(t_0)\Le \frac{p^{t_0-1}\beta}{d_0}\mathbf w,\qquad
 \mathbf N(t_0)\Le d_0^r\mathbf w.
\end{equation}
For Table~\ref{tab:initial}, iterate \eqref{eq:levelrec}
on levels $1$ through $t_0+2$ with integer entries. Normalize
the widths only when taking the maximum at $t_0$.
For $p=5$ we obtain
\begin{equation*}
 \mathbf W(6)^{\mathsf T}=(3416,6085,8006,958),\qquad
 \mathbf N(6)^{\mathsf T}=(908,1692,2446,230).
\end{equation*}

\begin{table}[!ht]
\centering
\begin{tabular}{lrrrrr}
\toprule
$p$ & $2$ & $3$ & $5$ & $7$ & $11$\\
\midrule
Widths & 972 & 871 & 920 & 980 & 989\\
Exponents & 744 & 484 & 814 & 882 & 993\\
\bottomrule
\end{tabular}
\caption{Ceilings of $1000$ times the largest componentwise ratios of the
left sides to the right sides in \eqref{eq:initial}.}
\label{tab:initial}
\end{table}

Choose the nonnegative integer $k$ with
$d_0(p/\beta)^k\Le d<d_0(p/\beta)^{k+1}$ and take $t=t_0+k$.
Iterate \eqref{eq:envelopes} from \eqref{eq:initial}, using
\eqref{eq:weights} at each step. Since $\mathbf w_1=1$, we obtain
\begin{equation*}
 \frac{d\mathbf W(t)_1}{p^t}\Le\frac d{d_0}(\beta/p)^{k+1}<1,\qquad
 \mathbf N(t)_1\Le d_0^r\beta^k\Le d^r.
\end{equation*}
Thus $d\mathbf W_j(t)_1/p^t<p^{j-1}$ for every $j\Ge1$.
For any $J\Ge1$ with $2p^J>d$, Lemma~\ref{lem:recover} gives
\begin{equation*}
 |E(g)+E(h)|\Le s^N,\qquad
 N=\sum_{j=1}^J\mathbf N_j(t)_1\Le\mathbf N(t)_1-1.
\end{equation*}
Hence $N+1\Le d^r\Le d^{4\ln p}$.
\end{proof}

For $d\Ge3$, three cases remain after Lemma~\ref{lem:layers}.
We must treat all primes $p\Ge13$, as well as $3\Le d\Le5$ for
$p=7$ and $3\Le d\Le36$ for $p=11$.

\Needspace{10\baselineskip}
\section{Binary subdivision and integer carries}\label{sec:carries}
For large $p$, the basic inclusion in Section~\ref{sec:layers}
gives only a small reduction in the width bound at each step. Let $K$ be a
field of characteristic $p>0$ and let $0\ne f=gh$ in $K[X_1,\ldots,X_n]$.
Write $s=\sigma(f)$ and let $d$ be the individual degree of $f$.
Recall that $\mathsf{U}_j$ is the union of the supports of products of slices
of $g$ and $h$ modulo $p^j$. The argument for $\mathsf{U}_j$ in
Lemma~\ref{lem:groups} gives
\begin{equation*}
                 p\cdot \mathsf{U}_j\subseteq(p-1)\mathsf{U}_j+\mathsf{U}_{j-1}
                       \qquad(j\Ge1).
\end{equation*}
If $\mathsf{U}_j$ and $\mathsf{U}_{j-1}$ are covered by boxes of widths at most
$w$ and $v$, respectively, this inclusion gives boxes covering $\mathsf{U}_j$
of width at most $((p-1)w+v)/p$. Even when $v=0$, the resulting
bound is $(1-1/p)w$. This factor approaches one as $p$ increases.

We fix a power $q$ of $p$ and vary the powers of $g$ and $h$.
Doubling these powers allows us to use $E(f^q)=q\cdot E(f)$.
Translating a box by the vectors in this set gives at most $s$
boxes of the same width. We will count the boxes and bound their
widths by two recurrences. To recover a prescribed sum in
$E(g)+E(h)$, we then halve the powers at successive levels of a
binary tree. The three boxes at a parent and its two children
will determine an integer vector, and these vectors will add up
to the prescribed sum.

\subsection{Doubling the powers}
When $q>p$, the vectors in $E(g^p)$ can belong to several
residue classes modulo $q$. Removing a second slice restriction,
as in Lemma~\ref{lem:groups}, could change the chosen coefficient.
To obtain a doubling after removing just one restriction, we use
two kinds of products.

\begin{definition}
Fix an odd prime $p$ and a power $q$ of $p$.
For each integer $a\Ge0$, the \emph{sets of exponents}
$\mathsf{V}_a$ and $\mathsf{C}_a$ are given by
\begin{align*}
 \mathsf{V}_a&=\bigcup_{\boldsymbol\rho,\boldsymbol\tau}
 E\bigl((P^a)\langle\boldsymbol\rho;q\rangle(Q^a)\langle\boldsymbol\tau;q\rangle\bigr),\\
 \mathsf{C}_a&=\bigcup_{\boldsymbol\rho,\boldsymbol\tau,\boldsymbol\eta}
 E\bigl((P^{2a})\langle\boldsymbol\rho;q\rangle(Q^a)\langle\boldsymbol\tau;q\rangle
                       (Q^a)\langle\boldsymbol\eta;q\rangle\bigr),
\end{align*}
where the unions include both $(P,Q)=(g,h)$ and $(P,Q)=(h,g)$.
Each residue vector ranges independently over
$(\mathbb Z/q\mathbb Z)^n$.
\end{definition}

Each product uses $a$ copies of each factor for $\mathsf{V}_a$
and $2a$ for $\mathsf{C}_a$. Hence
\begin{equation*}
 \mathsf{V}_a\subseteq[0,ad]^n\cap\mathbb Z^n,\qquad
 \mathsf{C}_a\subseteq[0,2ad]^n\cap\mathbb Z^n.
\end{equation*}
In $\mathsf{C}_a$ we use $g,h$ directly, whereas $\mathsf{C}_{j,b}$
in Table~\ref{tab:products} uses their slices modulo $p^{j-1}$.
Write $m=(p-1)/2=2k+e$, with $k\Ge0$ an integer and $e\in\{0,1\}$.

\begin{lemma}
For each $a\Ge0$,
\begin{equation}\label{eq:double}
 p\cdot \mathsf{V}_a\subseteq \mathsf{V}_a+m\mathsf{C}_a,\qquad
 p\cdot \mathsf{C}_a\subseteq(p-m)\mathsf{C}_a+k\mathsf{C}_{2a}+e\mathsf{V}_{2a}.
\end{equation}
For each integer $\epsilon\Ge0$,
\begin{equation}\label{eq:stop}
 \mathsf{V}_{q+\epsilon}\subseteq q\cdot E(f)+\mathsf{V}_\epsilon,\qquad
 \mathsf{C}_{q+\epsilon}\subseteq 2(q\cdot E(f))+\mathsf{C}_\epsilon.
\end{equation}
\end{lemma}
\begin{proof}
Fix $(P,Q)=(g,h)$ or $(h,g)$ and write
$W=(Q^a)\langle\boldsymbol\tau;q\rangle$ and $T=(P^{2a})\langle\boldsymbol\rho;q\rangle$.
Consider a nonzero coefficient in a product defining $\mathsf{V}_a$ or $\mathsf{C}_a$.
Its exponent vector determines the residue of the first slice
for $\mathsf{V}_a$ and of the last slice
for $\mathsf{C}_a$ once the other residues are fixed. Removing that restriction and applying
Frobenius preserves the nonzero contribution at $p$ times the
original exponent vector. We use the identities
\begin{align*}
 (P^aW)^p&=(P^aW)(P^{2a}W^2)^m,\\
 (TWQ^a)^p&=(TW^2)^m(TWQ^a)(T^2Q^{4a})^k(TQ^{2a})^e.
\end{align*}
In the first identity expand $P^a$ and $P^{2a}$ into slices to
obtain the first inclusion in \eqref{eq:double}. In the second
identity the factors $(TW^2)^m(TWQ^a)$ give $m+1=p-m$ summands
in $\mathsf{C}_a$. The remaining $m$ copies of $TQ^{2a}$ form $k$ pairs
$T^2Q^{4a}$ and leave $e$ unpaired copies. Expanding $Q^{4a}$
and $Q^{2a}$ into slices gives $E(T^2Q^{4a})\subseteq \mathsf{C}_{2a}$
with $P$ and $Q$ interchanged, and $E(TQ^{2a})\subseteq \mathsf{V}_{2a}$.
For \eqref{eq:stop}, every vector in $E(P^q)$ or $E(Q^q)$ is
congruent to $\mathbf0$ modulo $q$ by Frobenius. We can therefore factor out $f^q$ from
the first product and $f^{2q}$ from the second without changing
the residues of the remaining factors. The inclusions follow
from $E(f^q)=q\cdot E(f)$ and $E(f^{2q})\subseteq 2(q\cdot E(f))$.
\end{proof}

Fix an integer $\ell\Ge1$. Let $q+\epsilon$ be the least multiple
of $2^\ell$ at least $q$ and put
\begin{equation*}
        r_i=(q+\epsilon)/2^i\qquad(0\Le i\Le\ell).
\end{equation*}
Since $2r_i=r_{i-1}$, the inclusions in \eqref{eq:double} for
$a=r_i$ involve only the powers at levels $i$ and $i-1$.
At level zero we can use \eqref{eq:stop} immediately.

After $t$ steps, let $v_i(t),w_i(t)$ denote the normalized width
bounds for $\mathsf{V}_{r_i},\mathsf{C}_{r_i}$, and $N_i(t),M_i(t)$
the exponents of $s$ in the bounds on the numbers of boxes.
The recurrences are independent of $q$ and $\ell$, so we define
them for all integers $i,t\Ge0$. The initial values are
\begin{align*}
 v_0(t)=w_0(t)&=0, & N_0(t)&=1, & M_0(t)&=2,\\
 v_i(0)=w_i(0)&=1, & N_i(0)&=0, & M_i(0)&=0\qquad(i\Ge1).
\end{align*}
For $i\Ge1$ let
\begin{equation}\label{eq:fractions}
 \begin{aligned}
 p v_i(t+1)&=v_i(t)+(p-1)w_i(t),\\
 p w_i(t+1)&=(p-m)w_i(t)+2k w_{i-1}(t)+e v_{i-1}(t).
 \end{aligned}
\end{equation}
These convex combinations keep $v_i(t),w_i(t)$ in $[0,1]$.
The exponents of $s$ satisfy
\begin{equation}\label{eq:counts}
 \begin{aligned}
 N_i(t+1)&=N_i(t)+m M_i(t),\\
 M_i(t+1)&=(p-m)M_i(t)+kM_{i-1}(t)+eN_{i-1}(t).
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:width}
For $0\Le i\Le\ell$ and $t\Ge0$, the following upper bounds
hold for the number and width of boxes in a cover of each set.
\begin{equation*}
 \begin{array}{ccc}
 \text{Set}&\text{Number of boxes}&\text{Width}\\[2pt]
 \mathsf{V}_{r_i}&s^{N_i(t)}&d\bigl(r_0 v_i(t)+\epsilon\bigr)/2^i\\[2pt]
 \mathsf{C}_{r_i}&s^{M_i(t)}&2d\bigl(r_0 w_i(t)+\epsilon\bigr)/2^i
 \end{array}
\end{equation*}
\end{lemma}
\begin{proof}
At $i=0$, \eqref{eq:stop} gives at most $s$ translates of
$[0,\epsilon d]^n$ and at most $s^2$ translates of
$[0,2\epsilon d]^n$, for every $t$. At $t=0$ and $i\Ge1$ the
single boxes $[0,r_i d]^n$ and $[0,2r_i d]^n$ suffice.

Suppose the bounds hold at $t$. For each inclusion in
\eqref{eq:double} with $a=r_i$, add one box from each summand
and divide the resulting box by $p$. The numbers of choices
multiply, giving \eqref{eq:counts}. The widths add before
division by $p$. In units of $d/2^i$ the first sum of widths is
at most
\begin{equation*}
       r_0 v_i(t)+\epsilon+2m\bigl(r_0 w_i(t)+\epsilon\bigr).
\end{equation*}
In units of $2d/2^i$ the second is at most
\begin{equation*}
 (p-m)\bigl(r_0 w_i(t)+\epsilon\bigr)
       +2k\bigl(r_0 w_{i-1}(t)+\epsilon\bigr)
       +e\bigl(r_0 v_{i-1}(t)+\epsilon\bigr).
\end{equation*}
In both sums the coefficient of $\epsilon$ is $p$.
Division by $p$ now gives the bounds by \eqref{eq:fractions}.
\end{proof}

\subsection{Recovering integer carries}
We use the covers of $\mathsf{V}_{r_i}$ to recover a prescribed
sum in $E(g)+E(h)$. Assign a vector $\mathbf z\in\mathbb Z^n$
to each node of a complete binary tree of depth $\ell$. At every
internal node require $\mathbf z$ to be congruent modulo $q$
to the sum of the vectors at its two children. The \emph{carry}
at an internal node is the integer vector
\begin{equation*}
     \frac{\mathbf z_{\mathrm{left}}+\mathbf z_{\mathrm{right}}-\mathbf z}{q},
\end{equation*}
where the subscripts refer to the children. If the widths of the
three boxes containing these vectors sum to less than $q$, then
the boxes determine the carry. Indeed, the box for the numerator
contains at most one point of $q\mathbb Z^n$.

\begin{lemma}\label{lem:carry}
Suppose $0\ne f=gh$ over a field of odd characteristic $p$.
Let $s=\sigma(f)$, let $d\Ge3$ be the individual degree of $f$ and put
$\ell=\lfloor\log_2 d\rfloor$. Suppose an integer $T\Ge0$ satisfies
\begin{equation}\label{eq:condition}
           d\bigl(v_{i-1}(T)+v_i(T)\bigr)<2^{i-1}
                       \qquad(1\Le i\Le\ell).
\end{equation}
Then $|E(g)+E(h)|\Le s^N$, where
\begin{equation}\label{eq:cost}
 N=\sum_{i=1}^{\ell}2^i N_i(T)\Le (p^T-1)/2.
\end{equation}
\end{lemma}
\begin{proof}
Since $\epsilon<2^\ell$, we have $r_0/q=1+\epsilon/q\to1$
as $q$ runs through increasing powers of $p$. By the strict
inequalities in \eqref{eq:condition}, we can take $q$ large
enough that $\epsilon d<q$ and
\begin{equation*}
 d\bigl(r_0(v_{i-1}(T)+v_i(T))+2\epsilon\bigr)<2^{i-1}q
                   \qquad(1\Le i\Le\ell).
\end{equation*}
At the leaves we have $r_\ell d<2q$, since
\begin{equation*}
 2^\ell r_\ell d=(q+\epsilon)d<q(d+1)\Le2^{\ell+1}q.
\end{equation*}

Fix $\mathbf u\in E(g^\epsilon)$ and $\mathbf v\in E(h^\epsilon)$.
For each $\mathbf c=\mathbf a+\mathbf b$ with $\mathbf a\in E(g)$
and $\mathbf b\in E(h)$, place the pair
\begin{equation*}
 q\mathbf a+\mathbf u\in E(g^{r_0}),\qquad
 q\mathbf b+\mathbf v\in E(h^{r_0})
\end{equation*}
at the root. Indeed, in $g^qg^\epsilon$ the residue determines
$\mathbf u$ because $\epsilon d<q$, and then the other summand is
forced. The same argument applies to $h$. At level $i<\ell$, write
the first vector as a sum of two vectors in $E(g^{r_{i+1}})$,
using $g^{r_i}=(g^{r_{i+1}})^2$. Do the same for $h$. Give each
child one vector from each factor. Thus the sum of each pair
equals the sum of the two child pairs.

At the root take $\mathbf z=\mathbf u+\mathbf v$. At each other
node at level $i$, take $\mathbf z\in\mathsf{V}_{r_i}$ from the
support of the product of the two slices containing the chosen
terms. This product is nonzero and all its exponent vectors are
congruent to the sum of the pair modulo $q$. At a leaf we may
take the sum itself by Lemma~\ref{lem:separation}, since $r_\ell d<2q$.
When we add the carries, each intermediate vector occurs once with
each sign. The leaf vectors sum to the sum of the root pair, so
the carries add up to
\begin{equation*}
       \frac{(q\mathbf c+\mathbf u+\mathbf v)-(\mathbf u+\mathbf v)}q
       =\mathbf c.
\end{equation*}

Use the singleton $\{\mathbf u+\mathbf v\}$ at the root and fix
the covers from Lemma~\ref{lem:width} at $t=T$ for every other
level, independently of $\mathbf c$. At a parent at level $i-1$
the widths of the three boxes sum to at most
\begin{equation*}
 \frac{d}{2^{i-1}}\bigl(r_0(v_{i-1}(T)+v_i(T))+2\epsilon\bigr)<q.
\end{equation*}
Consequently a choice of boxes determines all carries and hence
$\mathbf c$. There are $2^i$ nodes at level $i$, so there are at
most $s^N$ choices with $N$ as in \eqref{eq:cost}.

To bound $N$, put
\begin{equation*}
 A(t)=\sum_{i=1}^\ell 2^i N_i(t),\qquad
 B(t)=\sum_{i=1}^\ell 2^{i-1}M_i(t).
\end{equation*}
Summing \eqref{eq:counts} gives
\begin{align*}
 A(t+1)&=A(t)+(p-1)B(t),\\
 B(t+1)&\Le(p-m)B(t)+2k\bigl(B(t)+1\bigr)+e\bigl(A(t)+1\bigr).
\end{align*}
In the second line we shifted the index in the last two sums,
used $M_0(t)=2$ and $N_0(t)=1$, and extended the shifted sums through
$i=\ell$. Since $A(0)=B(0)=0$ and $2k+e=m=(p-1)/2$, induction
gives $\max\{A(t),B(t)\}\Le(p^t-1)/2$. Taking $t=T$ proves
\eqref{eq:cost}.
\end{proof}

\subsection{A common iteration count for all levels}
Each additional application of \eqref{eq:double} improves the
width bounds or leaves them unchanged, while the upper bound
on $N$ in \eqref{eq:cost} grows exponentially. We need one
iteration count $T$ satisfying \eqref{eq:condition} at every
level of the binary tree. For
$p\Ge13$, it suffices to find such a $T\Le4\ln d$, since then
$N+1\Le p^T\Le p^{4\ln d}=d^{4\ln p}$.
We verify the width condition within this bound.

\begin{lemma}\label{lem:depth}
Let $p\Ge13$ be prime and $d\Ge3$ an integer. Choose the unique
integer $T$ satisfying $(9/7)^T\Le d<(9/7)^{T+1}$.
Then the normalized widths in \eqref{eq:fractions} satisfy
\begin{equation*}
       d\bigl(v_{i-1}(T)+v_i(T)\bigr)<2^{i-1}
                \qquad(1\Le i\Le\lfloor\log_2 d\rfloor).
\end{equation*}
\end{lemma}
\begin{proof}
For fixed $i,t$, both normalized widths in \eqref{eq:fractions} are
nonincreasing in $p$ within each residue class modulo four.
To see this, first observe that
\begin{equation*}
                v_i(t)\Ge w_i(t)\Ge v_{i-1}(t)\qquad(i\Ge1).
\end{equation*}
The inequalities hold at $t=0$. In this proof a prime on a
sequence denotes its value at $t+1$, and an unprimed symbol
denotes its value at $t$. Thus
\begin{equation*}
 v_i'=w_i+\frac{v_i-w_i}{p},\qquad
 w_i'=w_i-\frac m p(w_i-w_{i-1})+\frac e p(v_{i-1}-w_{i-1}).
\end{equation*}
Thus $v_i'\Ge w_i\Ge w_i'$, and for $i\Ge2$,
\begin{equation*}
 p(w_i'-v_{i-1}')=(p-m)(w_i-w_{i-1})-(1-e)(v_{i-1}-w_{i-1})\Ge0.
\end{equation*}
Here $w_i\Ge v_{i-1}\Ge w_{i-1}$ and $p-m\Ge1-e$.
For $i=1$ use $v_0'=0$. With $e$ fixed, $m/p$ increases and
$1/p$ decreases with $p$. On ordered inputs the two updates
therefore decrease weakly with $p$. Since \eqref{eq:fractions}
has nonnegative coefficients, induction gives the comparison.
It suffices to check $p=13$ and $p=19$, the least primes at least
$13$ in the two odd residue classes modulo four.

To express \eqref{eq:condition} in terms of a single sequence and
apply \eqref{eq:fractions} to it, put
\begin{equation*}
 F_i(t)=\frac{v_{i-1}(t)+v_i(t)}{2^{i-1}},\qquad
 G_i(t)=\frac{w_{i-1}(t)+w_i(t)}{2^{i-1}}\qquad(i\Ge1).
\end{equation*}
Set $F_0=G_0=0$. At $t=0$ both sequences at positive indices start
with $1,1,1/2,1/4,\ldots$. By \eqref{eq:fractions},
\begin{equation}\label{eq:contract}
 p F_i'=F_i+(p-1)G_i,\qquad
 p G_i'=(p-m)G_i+kG_{i-1}+(e/2)F_{i-1}.
\end{equation}
We need $dF_i(T)<1$ for all required $i$. Since $(9/7)^4<3\Le d$,
we have $T\Ge4$. For $4\Le t\Le9$, Table~\ref{tab:short} checks
the maximal degree $u=\lfloor(9/7)^{t+1}\rfloor$.
Since $u\Le12$, it suffices to take $i\Le3$.

\begin{table}[!ht]
\centering
\begin{tabular}{crrrrrr}
\toprule
$t$ & 4&5&6&7&8&9\\
\midrule
$u$ & 3&4&5&7&9&12\\
$p=13$ & 505&958&749&644&905&803\\
$p=19$ & 461&934&721&610&901&792\\
\bottomrule
\end{tabular}
\caption{Degree limits and ceilings of $1000u\max_i F_i(t)$ for
$1\Le i\Le\lfloor\log_2 u\rfloor$.}
\label{tab:short}
\end{table}
\FloatBarrier

At $t=10$ the ceilings of $1000(9/7)^{11}$ times the maxima of
$F_i,G_i$ are $(961,711)$ for $p=13$ and $(981,747)$ for $p=19$.
Iterate \eqref{eq:contract} ten times up to $i=12$.
By induction on $t$ in \eqref{eq:fractions}, $v_i(t)=w_i(t)=1$ for
$i>t$. Thus at $t=10$ both sequences have
the decreasing tail $2^{2-i}$ for $i\Ge12$. The two ceilings
for $F_i$ are below $1000$ and those for $G_i$ are below $750$.
Hence at $t=10$,
\begin{equation*}
 F_i(t)\Le(7/9)^{t+1},\qquad G_i(t)\Le\tfrac34(7/9)^{t+1}.
\end{equation*}
For $(p,m,k,e)=(13,6,3,0),(19,9,4,1)$ we have
\begin{equation*}
 1+\tfrac34(p-1)\Le 7p/9,\qquad
 \tfrac34(p-m+k)+e/2\Le 7p/12.
\end{equation*}
Thus \eqref{eq:contract} preserves both estimates, and
$d<(9/7)^{T+1}$ gives \eqref{eq:condition}.
\end{proof}

For $d\Ge3$, Lemma~\ref{lem:layers} and
Lemmas~\ref{lem:carry} and~\ref{lem:depth} give $N+1\Le d^{4\ln p}$
except for finitely many pairs $(p,d)$. For the remaining pairs
we use the exact sum in \eqref{eq:cost}.

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
If $s=1$, both factors are monomials since the differences between
highest and lowest powers add in each variable. This includes
$d=0$. For $d=1$, Lemma~\ref{lem:low} gives $E(g)+E(h)=E(f)$, so
$\sigma(g)\Le s$ by \eqref{eq:sumset}. Assume $s,d\Ge2$.
Whenever $|E(g)+E(h)|\Le s^N$, inequality \eqref{eq:sumset} gives
\begin{equation*}
      \sigma(g)+\sigma(h)\Le |E(g)+E(h)|+1\Le s^N+1\Le s^{N+1}.
\end{equation*}
For $d=2$ we may take $N=2$ by Lemma~\ref{lem:low}, and
$3<2^{4\ln2}\Le2^{4\ln p}$. Now assume $d\Ge3$.
Lemma~\ref{lem:layers} applies for $p\Le5$,
for $p=7$ with $d\Ge6$, and for $p=11$ with $d\Ge37$.
For $p\Ge13$, use Lemmas~\ref{lem:carry} and~\ref{lem:depth}.
Since $\ln(9/7)=\ln\bigl((1+1/8)/(1-1/8)\bigr)>1/4$, we obtain
\begin{equation*}
                N+1\Le (p^T+1)/2\Le p^T\Le p^{4\ln d}=d^{4\ln p}.
\end{equation*}

\begin{table}[!ht]
\centering
\begin{tabular}{ccrrr}
\toprule
$p$ & $[l,u]$ & $T$ & \textbf{Width} & $N+1$\\
\midrule
7 & $[3,3]$ & 4 & 639 & $487$\\
7 & $[4,4]$ & 6 & 883 & $30\thinspace 259$\\
7 & $[5,5]$ & 7 & 730 & $153\thinspace 217$\\
\midrule
11 & $[3,3]$ & 3 & 972 & $401$\\
11 & $[4,5]$ & 6 & 870 & $392\thinspace 251$\\
11 & $[6,7]$ & 7 & 765 & $2\thinspace 911\thinspace 801$\\
11 & $[8,8]$ & 8 & 996 & $53\thinspace 609\thinspace 851$\\
11 & $[9,11]$ & 9 & 940 & $438\thinspace 576\thinspace 401$\\
11 & $[12,15]$ & 10 & 860 & $3\thinspace 453\thinspace 821\thinspace 251$\\
11 & $[16,17]$ & 11 & 974 & $60\thinspace 973\thinspace 177\thinspace 401$\\
11 & $[18,24]$ & 12 & 980 & $510\thinspace 899\thinspace 595\thinspace 451$\\
11 & $[25,31]$ & 13 & 885 & $4\thinspace 155\thinspace 181\thinspace 538\thinspace 001$\\
11 & $[32,36]$ & 14 & 950 & $71\thinspace 285\thinspace 308\thinspace 908\thinspace 451$\\
\bottomrule
\end{tabular}
\caption{Iteration counts and exponents for the remaining degrees. The width column
is the ceiling of $1000$ times the largest ratio of the left side
to the right side of \eqref{eq:condition} at $d=u$.}
\label{tab:exceptions}
\end{table}
\FloatBarrier

For each remaining pair $(p,d)$, Table~\ref{tab:exceptions}
specifies an interval $[l,u]$ containing $d$ and a number $T$
of iterations. At the upper endpoint $u$ the width column is below $1000$.
For $d\Le u$, the left side of \eqref{eq:condition} can only
decrease, and $\lfloor\log_2 d\rfloor\Le\lfloor\log_2 u\rfloor$.
The sum in \eqref{eq:cost} has nonnegative terms, so its value
at $u$ bounds the value at $d$. To compare
the exponent $N$ with $d^{4\ln p}$ we use the smallest degree
$l$. In each row
$N+1\Le l^r$, where $r$ is the exponent in Table~\ref{tab:weights}.

To verify the entries using integer arithmetic, iterate
\eqref{eq:fractions} on $p^tv_i(t),p^tw_i(t)$ by omitting the
divisor $p$. Divide the entries at $T$ by $p^T$ to check the widths.
Compute $N_i(T)$ directly by \eqref{eq:counts} and sum the
terms in \eqref{eq:cost} at $d=u$.
Raise both sides of $N+1\Le l^r$ to the denominator of $r$ to
check the exponent. By \eqref{eq:weights}, $r<4\ln p$, so
$N+1\Le l^r\Le d^{4\ln p}$.
\end{proof}
\FloatBarrier

\Needspace{10\baselineskip}
\section{Complex factors of integer polynomials}\label{sec:coefficients}
The proof in positive characteristic relied on the fact that
taking a $p$th power preserves sparsity. For integer polynomials
we use the fact that every nonzero integer has absolute value at
least one. Let $0\ne f\in\mathbb Z[X_1,\ldots,X_n]$ have sparsity
$s=\sigma(f)$ and individual degree $d$, and write $f=gh$ over $\mathbb C$.

For $P\in\mathbb C[X_1,\ldots,X_n]$, recall that $E(P)$ is the
set of exponent vectors $\mathbf a\in\mathbb Z_{\Ge0}^n$ for which
$P_{\mathbf a}=[\mathbf X^{\mathbf a}]P\ne0$. When $P\ne0$,
its coefficient vector $(P_{\mathbf a})_{\mathbf a\in E(P)}$
has $\sigma(P)$ complex entries. Its Euclidean norm and maximum
norm are
\begin{equation*}
 \norm{P}_2=\biggl(\sum_{\mathbf a\in E(P)}|P_{\mathbf a}|^2\biggr)^{1/2},
 \qquad
 \norm{P}_\infty=\max_{\mathbf a\in E(P)}|P_{\mathbf a}|.
\end{equation*}
Both norms are zero for the zero polynomial. If $g$ has integer
coefficients, each term contributes at least one to $\norm{g}_2^2$,
so $\sigma(g)\Le\norm{g}_2^2$. For complex coefficients, replacing
$g,h$ by $\lambda g,\lambda^{-1}h$ with $\lambda\ne0$ can make
$\norm{g}_2$ arbitrarily small without changing $f$ or $\sigma(g)$.

For any $\mathbf b\in E(h)$, the polynomial $h_{\mathbf b}g$
is unchanged by this rescaling, since
$(\lambda^{-1}h_{\mathbf b})(\lambda g)=h_{\mathbf b}g$.
We will choose $\mathbf b$ so as to bound $\norm{h_{\mathbf b}g}_2^2$
in terms of $\norm{f}_2^2$. We isolate the term of $h$ at
$\mathbf b$ in at most $\log_2 s$ steps. For $d\Ge1$ a factor
of $2^{d-1}$ per step in the squared norm gives a total factor
of at most $s^{d-1}$. We then use integrality and conjugation
to convert the norm estimate into a bound on $\sigma(g)$.

\subsection{An endpoint coefficient inequality}
We reduce the norm estimate to one variable by evaluating the other
variables at roots of unity. For an integer $d\Ge1$, put
$\Omega=\{z\in\mathbb C:z^{d+1}=1\}$. If $P$ is a polynomial in
$n$ variables of individual degree at most $d$, then
\begin{equation}\label{eq:parseval}
 \norm{P}_2^2=\frac{1}{(d+1)^n}
          \sum_{\mathbf z\in\Omega^n}|P(\mathbf z)|^2.
\end{equation}
Indeed, for $0\Le j,k\Le d$ the average of $z^{j-k}$ over
$\Omega$ is one if $j=k$ and zero otherwise. Expanding the square
and averaging in each coordinate leaves exactly the squared
moduli of the coefficients.

For a nonzero univariate polynomial $Q$, let $l$ and $u$ be the
smallest and largest exponents with nonzero coefficients. We call
$[t^l]Q$ and $[t^u]Q$ the \emph{endpoint coefficients} of $Q$.
The lower endpoint need not be the constant term.

\begin{lemma}\label{lem:endpoint}
Let $P,Q\in\mathbb C[t]$ be nonzero with $\deg(PQ)\Le d$, where
$d\Ge1$ is an integer. For either endpoint coefficient $\gamma$ of $Q$,
\begin{equation}\label{eq:endpoint}
                |\gamma|^2\norm{P}_2^2\Le 2^{d-1}\norm{PQ}_2^2.
\end{equation}
\end{lemma}

We defer the proof of Lemma~\ref{lem:endpoint} to the end of
Section~\ref{sec:logmean}. For $d\Ge5$ we use the logarithmic
mean in Lemmas~\ref{lem:average} and~\ref{lem:arcs}.
For $1\Le d\Le4$ we compare coefficients directly.

For the uniform norm on the unit disk, \citet{Boyd92} bounded the norm
of a monic factor in terms of the norm and degree of the monic
product. As \citet[following Corollary~2.5]{Pritsker01} observed,
comparing norms gives related bounds for integral means. For a
polynomial of degree at most $d$, Cauchy--Schwarz bounds the
squared uniform norm by $d+1$ times the squared coefficient norm.
To avoid the factor $d+1$, we use the circles in
\citet[equations~(3.1)--(3.2)]{Pritsker01} with centers in
$\Omega$ and combine their logarithmic means by a weighted
arithmetic--geometric mean inequality.

Write $\mathbb T=\{z\in\mathbb C:|z|=1\}$ and let $m$ be normalized
arc length on $\mathbb T$, so $\D m(e^{i\theta})=\D\theta/(2\pi)$.
For each $w\in\mathbb C$ we have
\begin{equation}\label{eq:mean}
         \int_{\mathbb T}\ln|z-w|\,\D m(z)=\ln\max\{1,|w|\}.
\end{equation}
For $|w|<1$ integrate the real part of the series for the principal
logarithm $\log(1-w/z)$. For $|w|>1$ factor out $-w$. On the boundary
rotate to $w=1$ and write $z=e^{i\theta}$. For $1/2\Le r<1$,
\begin{equation*}
  2\sin^2(\theta/2)\Le |e^{i\theta}-r|^2
          =(1-r)^2+4r\sin^2(\theta/2)\Le4.
\end{equation*}
Thus $\bigl|\ln|e^{i\theta}-r|\bigr|$ is bounded by the integrable
function $\ln 2-\ln|\sin(\theta/2)|$. Let $r$ tend to one and use
dominated convergence.

For a nonzero univariate polynomial $R$, its \emph{Mahler measure} is
\begin{equation*}
 \mathcal M(R)=\exp\int_{\mathbb T}\ln|R(z)|\,\D m(z).
\end{equation*}
By \eqref{eq:mean}, it equals the modulus of the leading
coefficient times the product of $\max\{1,|\lambda|\}$ over
the roots $\lambda$ with multiplicity. Thus $\mathcal M$ is
multiplicative and bounds the modulus of either endpoint
coefficient, since removing factors of $t$ leaves the measure
unchanged. Also $\mathcal M(R)\Le\norm{R}_2$ by the
arithmetic--geometric mean inequality applied to $|R|^2$ and
orthogonality of the powers of $z$ on $\mathbb T$.

\begin{lemma}\label{lem:average}
Let $P,Q\in\mathbb C[t]$ be nonzero with $\deg(PQ)\Le d$,
where $d\Ge1$ is an integer. For either endpoint coefficient
$\gamma$ of $Q$, there exists $a\in[0,1]$ such that
\begin{equation}\label{eq:two}
 \frac{|\gamma|^2\norm{P}_2^2}{\norm{PQ}_2^2}
    \Le\exp\int_{\mathbb T}\ln\bigl(1-a+a|1+w|^{2d}\bigr)\,\D m(w).
\end{equation}
\end{lemma}
\begin{proof}
If $\gamma$ is the lower endpoint coefficient of $Q$, replace
each of $P,Q$ by its reversal, obtained by sending a polynomial
$R$ of degree $b$ to $t^bR(1/t)$. As degrees add under multiplication,
the product of the two reversals is the reversal of $PQ$.
Reversal preserves the coefficient norm and does not increase
degree. Thus we may assume that $\gamma$ is the leading coefficient
of $Q$.

Write $L=PQ=\sum_{j=0}^d L_jt^j$. For each $z\in\Omega$ put
\begin{equation*}
 R_z(w)=L\bigl(z(1+w)\bigr),\qquad
 b_z=\mathcal M(R_z)^2>0,\qquad B=\sum_{z\in\Omega} b_z.
\end{equation*}
As polynomials in $w$, the two factors of $R_z$ have constant
term $P(z)$ and leading coefficient $\gamma z^{\deg Q}$,
respectively. Hence $|\gamma P(z)|^2\Le b_z$, and
\eqref{eq:parseval} gives $|\gamma|^2\norm{P}_2^2\Le B/(d+1)$.

The choice of weights $b_z/B$ lets us estimate $B$ using a
single circle integral. Outside the finite set of zeros of the
$R_z$, concavity of the logarithm gives
\begin{equation*}
 \sum_{z\in\Omega}\frac{b_z}{B}\ln\frac{|R_z(w)|^2}{b_z}
       \Le\ln\frac{\sum_{z\in\Omega}|R_z(w)|^2}{B}.
\end{equation*}
Each logarithm on the left has mean zero. Put $r=|1+w|$ and
apply \eqref{eq:parseval} in $z$ to obtain
\begin{equation*}
 \frac1{d+1}\sum_{z\in\Omega}|R_z(w)|^2
  =\sum_{j=0}^d |L_j|^2r^{2j}
  \Le\norm{L}_2^2\bigl(1-a+ar^{2d}\bigr),
 \qquad a=\frac{\sum_{j=0}^d j|L_j|^2}{d\norm{L}_2^2}.
\end{equation*}
Here $0\Le a\Le1$ and $r^{2j}\Le1-j/d+(j/d)r^{2d}$ by the
weighted arithmetic--geometric mean inequality. Substituting
this upper bound and integrating in $w$ yields
\begin{equation*}
 \ln\frac{B}{(d+1)\norm{L}_2^2}
 \Le\int_{\mathbb T}\ln\bigl(1-a+a|1+w|^{2d}\bigr)\,\D m(w).
\end{equation*}
The logarithm is integrable even at $a=1$ by \eqref{eq:mean}.
Combining this inequality with $|\gamma|^2\norm{P}_2^2\Le B/(d+1)$
proves \eqref{eq:two}.
\end{proof}

\subsection{Estimating the logarithmic mean}\label{sec:logmean}
The two terms inside the logarithm in \eqref{eq:two} need different
estimates on the two sides of $|1+w|=1$. On the arc where
$|1+w|\Ge1$ we factor out $|1+w|^{2d}$. The remaining power on
each arc is then at most one, and we can estimate its average
before maximizing over $a$.

\begin{lemma}\label{lem:arcs}
For $d\Ge5$ and $0\Le a\Le1$, the right side of
\eqref{eq:two} is at most $2^{d-1}$.
\end{lemma}
\begin{proof}
The integrand in \eqref{eq:two} is unchanged under complex
conjugation. With $w=e^{2iu}$ the circle average is therefore the
uniform average on $0\Le u\Le\pi/2$, where $r=|1+w|=2\cos u$.
For an interval $I$ of positive length write
$\langle F\rangle_I=|I|^{-1}\int_I F(u)\,\D u$. Take
$I=[0,\pi/3]$ and $J=[\pi/3,\pi/2]$. Their relative lengths are
$2/3$ and $1/3$, and $r=1$ at the common endpoint.
The first four terms of the alternating series for
$\arctan(1/\sqrt3)=\pi/6$ give $\pi>9\sqrt3/5$.
On $I$ factor out $r^{2d}$. Pairing $u$ with $\pi/3-u$ and
applying Jensen's inequality gives
\begin{equation*}
 \exp\langle\ln r^2\rangle_I
 \Le\langle 4\cos u\cos(\pi/3-u)\rangle_I
 =1+\frac{3\sqrt3}{\pi}<\frac83.
\end{equation*}
On $I$ we have $r\Ge1$. Substituting $x=\tan u$ gives
\begin{equation*}
 \langle r^{-2d}\rangle_I
 \Le\langle r^{-6}\rangle_I
 =\frac{3}{64\pi}\int_0^{\sqrt3}(1+x^2)^2\,\D x
 =\frac{9\sqrt3}{40\pi}<\frac18.
\end{equation*}
On $J$, concavity of $\ln\cos u$ gives
$\ln r\Le-\sqrt3(u-\pi/3)$ for $u<\pi/2$. Hence
\begin{equation*}
 \langle r^{2d}\rangle_J
 \Le\frac6\pi\int_{\pi/3}^\infty e^{-2d\sqrt3 (u-\pi/3)}\,\D u
 =\frac3{\pi d\sqrt3}<\frac18.
\end{equation*}
On $I$ write $1-a+a r^{2d}=r^{2d}(a+(1-a)r^{-2d})$.
Apply Jensen's inequality for $\ln$ to the second factor on $I$
and to $1-a+a r^{2d}$ on $J$. Combining the two averages with
weights $2/3$ and $1/3$ bounds the right side of \eqref{eq:two} by
\begin{equation*}
    (8/3)^{2d/3}
    \bigl(a+(1-a)/8\bigr)^{2/3}
    \bigl(1-a+a/8\bigr)^{1/3}.
\end{equation*}
The two bases depending on $a$ sum to $9/8$. For $x,y\Ge0$ with
$x+y=9/8$, the arithmetic--geometric mean inequality for $x/2,x/2,y$ gives
$x^2y\Le4(9/8)^3/27$.
At $d=5$ the cube of the bound is thus at most
$2^{23}/3^7<16^3$. Increasing $d$ by one multiplies the bound
by $(8/3)^{2/3}<2$.
\end{proof}

It remains to prove \eqref{eq:endpoint} when $d\Le4$.
If $\deg Q\Ge2$, then $\deg P\Le2$ and it suffices to estimate
each coefficient of $P$. When $Q$ is linear we can instead
expand the squared norm of $PQ$ directly.

\begin{proof}[Proof of Lemma~\ref{lem:endpoint}]
Lemmas~\ref{lem:average} and~\ref{lem:arcs} give \eqref{eq:endpoint}
for $d\Ge5$. Assume $d\Le4$ and set $b=\deg P$. For constant $Q$,
$\norm{PQ}_2=|\gamma|\norm{P}_2$, so we may take $Q$ nonconstant.
If $b\Le d-2$, expand $P$ as a product of linear factors. Each
of the $\binom bj$ contributions to $[t^j]P$ has modulus at most
$\mathcal M(P)$ by the product formula above. Since
$|\gamma|\Le\mathcal M(Q)$ and
$\sum_{j=0}^b\binom{b}{j}^2=\binom{2b}{b}$, we obtain
\begin{equation*}
 |\gamma|^2\norm{P}_2^2\Le\binom{2b}{b}\mathcal M(PQ)^2
                         \Le\binom{2b}{b}\norm{PQ}_2^2.
\end{equation*}
For $b=0,1,2$ the respective constants $1,2,6$ are at most
$2^{b+1}\Le2^{d-1}$.

Otherwise $b=d-1\Le3$ and $Q/\gamma$ is $t+\lambda$ or $1+\lambda t$.
Write $P=\sum_{j=0}^b P_jt^j$. Adjacent indices have opposite
parities, so Cauchy--Schwarz gives
\begin{equation*}
 \biggl(\sum_{j=1}^b |P_{j-1}P_j|\biggr)^2
 \Le b\sum_{j=1}^b |P_{j-1}P_j|^2
 \Le b\biggl(\sum_{j\text{ even}}|P_j|^2\biggr)
       \biggl(\sum_{j\text{ odd}}|P_j|^2\biggr)
 \Le\frac b4\norm{P}_2^4.
\end{equation*}
Expanding the squared norm and completing the square yields
\begin{equation*}
 \frac{\norm{PQ}_2^2}{|\gamma|^2\norm{P}_2^2}
 \Ge 1+|\lambda|^2-\sqrt b\,|\lambda|
 \Ge 1-b/4\Ge2^{-b},
\end{equation*}
where the last inequality holds for $b=0,1,2,3$.
\end{proof}

\subsection{Isolating a coefficient of the cofactor}
Applying Lemma~\ref{lem:endpoint} once for every variable
could cost a factor $2^{n(d-1)}$. We choose a variable only when
the cofactor still has two distinct terms. We then use the smaller
of two disjoint parts of the product to decide which endpoint to
keep.

For a polynomial in $n$ variables, collect the terms with the
same power of $X_i$. The coefficient of each power is a polynomial
in the other $n-1$ variables. If $l$ and $u$ are the least and greatest exponents of $X_i$
in $P$, the two \emph{endpoint restrictions} of $P$ are
$X_i^l[X_i^l]P$ and $X_i^u[X_i^u]P$. Each retains the full terms
of $P$ at the specified exponent. At either endpoint of a product the exponents add and
the coefficients multiply, since the coefficient ring has no
zero divisors.

We apply endpoint restrictions to both factors to select
$\mathbf b\in E(h)$. To estimate the norm of $h_{\mathbf b}g$,
where $h_{\mathbf b}=[\mathbf X^{\mathbf b}]h$, we apply the same
restrictions to $h$ alone and keep $g$ fixed.

\begin{lemma}\label{lem:choice}
Let $0\ne f=gh$ in $\mathbb C[X_1,\ldots,X_n]$.
Write $s=\sigma(f)$ and let $d\Ge1$ be the individual degree of $f$.
There exists $\mathbf b\in E(h)$, depending only on $E(f)$ and
$E(h)$, such that
\begin{equation}\label{eq:choice}
              |h_{\mathbf b}|^2\norm{g}_2^2\Le s^{d-1}\norm{f}_2^2.
\end{equation}
\end{lemma}
\begin{proof}
Start with $f_0=f$, $g_0=g$, $h_0=h$. While $\sigma(h_j)\Ge2$,
choose the least $i$ for which the vectors in $E(h_j)$ differ in
coordinate $i$. The two endpoint restrictions of $f_j=g_jh_j$
in $X_i$ have disjoint supports, since the exponent ranges add.
Take $f_{j+1}$ to be the restriction of smaller sparsity, choosing
the lower endpoint in a tie. Apply the same endpoint restriction
to $g_j$ and $h_j$ to obtain $g_{j+1}$ and $h_{j+1}$. Then
\begin{equation*}
         f_{j+1}=g_{j+1}h_{j+1}\ne0,\qquad
         \sigma(f_{j+1})\Le\sigma(f_j)/2.
\end{equation*}
Since $\sigma(f_j)\Ge1$, we reach $h_k=h_{\mathbf b}\mathbf X^{\mathbf b}$
with $2^k\Le s$. At each step $E(f_j)$ and $E(h_j)$ determine
$E(f_{j+1})$ and $E(h_{j+1})$. Thus $E(f)$ and $E(h)$ alone determine $\mathbf b$.

For the norm estimates we keep $g$ fixed. Since $h_j$ consists
of terms of $h$, the individual degree of $gh_j$ is at most $d$.
Fix all variables except $X_i$ at a point of $\Omega^{n-1}$.
If $g$ specializes to zero or the chosen endpoint coefficient
of $h_j$ vanishes, the specialized $gh_{j+1}$ is zero. Otherwise
the coefficient remains an endpoint, so Lemma~\ref{lem:endpoint}
applies. Average over $\Omega^{n-1}$. By \eqref{eq:parseval}
applied to the coefficients of each power of $X_i$, we obtain
\begin{equation*}
                \norm{gh_{j+1}}_2^2\Le2^{d-1}\norm{gh_j}_2^2.
\end{equation*}
Iteration gives \eqref{eq:choice}, since $2^k\Le s$ and
$\norm{gh_k}_2^2=|h_{\mathbf b}|^2\norm{g}_2^2$.
\end{proof}

\subsection{Integrality and algebraic conjugates}
Nonzero integers have absolute value at least one. For $g,h$ over
$\mathbb Z$ and $d\Ge1$, Lemma~\ref{lem:choice} gives
\begin{equation*}
 \sigma(g)\Le\norm{g}_2^2\Le |h_{\mathbf b}|^2\norm{g}_2^2
          \Le s^{d-1}\norm{f}_2^2\Le s^d\norm{f}_\infty^2.
\end{equation*}

Here $\mathbf b$ is the exponent vector of the term isolated in $h$
by Lemma~\ref{lem:choice}. For complex factors a nonzero product
$g_{\mathbf a}h_{\mathbf b}$ can have modulus less than one. We use the fact that it is an
\emph{algebraic integer}, a root of a monic polynomial in
$\mathbb Z[t]$. The product of its conjugates is a nonzero integer. Hence their squared moduli have average at least one.
We will sum this estimate over $\mathbf a$ with a single
choice of $\mathbf b$ valid for every conjugate.

The next lemma is the multivariate form of Dedekind's Prague
theorem \citep[Satz~V]{Dedekind1892}. The univariate statement
implies it by substituting $X_i=t^{(d+1)^{i-1}}$ for $d\Ge1$,
since distinct exponent vectors in $\{0,\ldots,d\}^n$ give
distinct powers of $t$. We give a direct proof.

\begin{lemma}\label{lem:integral}
Let $0\ne f\in\mathbb Z[X_1,\ldots,X_n]$ and write $f=gh$ over
$\mathbb C$. For all $\mathbf a,\mathbf b\in\mathbb Z_{\Ge0}^n$,
the product $g_{\mathbf a}h_{\mathbf b}$ is an algebraic integer.
\end{lemma}
\begin{proof}
It suffices to consider nonzero products. For each
$(\mathbf a,\mathbf b)\in E(g)\times E(h)$ set
$u_{\mathbf a,\mathbf b}=g_{\mathbf a}h_{\mathbf b}$.
Order vectors and pairs lexicographically, comparing $\mathbf a$
first. Write $f_{\mathbf c}=[\mathbf X^{\mathbf c}]f$, allowing zero
coefficients. Expanding $f_{\mathbf a+\mathbf b}u_{\mathbf a,\mathbf b}$ gives
\begin{equation*}
 u_{\mathbf a,\mathbf b}^2
   = f_{\mathbf a+\mathbf b}u_{\mathbf a,\mathbf b}
     -\sum_{\substack{\mathbf a'+\mathbf b'=\mathbf a+\mathbf b\\
                       \mathbf a'\ne\mathbf a}}
                u_{\mathbf a',\mathbf b}u_{\mathbf a,\mathbf b'}.
\end{equation*}
The sum runs over pairs in $E(g)\times E(h)$. In each summand
one of the two new pairs is earlier than
$(\mathbf a,\mathbf b)$, since either $\mathbf a'<\mathbf a$
or $\mathbf b'<\mathbf b$.

Order formal products of the $u_{\mathbf a,\mathbf b}$ first by their
number of factors and then lexicographically by their index pairs
sorted in nondecreasing order, with repetitions. In the first term
of the identity, the square is replaced by one factor times an
integer. In each other term the number of factors stays the same,
but an earlier pair replaces one of the repeated pairs. Thus each
new product is strictly smaller in this order. There are only
finitely many products of bounded length, so the reduction
terminates. We have expressed every product as an integer linear
combination of products with no repeated index pair.

There are $r=\sigma(g)\sigma(h)$ index pairs. Form a column
$\mathbf v\in\mathbb C^{2^r}$ with one entry for each subset of
these pairs, equal to the product of the corresponding $u$'s.
The empty subset gives the entry $1$, so $\mathbf v\ne\mathbf0$.
Fix $u=u_{\mathbf a,\mathbf b}$. By the reduction above each entry
of $u\mathbf v$ is an integer linear combination of the entries
of $\mathbf v$. Hence $M\mathbf v=u\mathbf v$ for an integer
matrix $M$ of size $2^r\times2^r$. Its characteristic polynomial
is monic with integer coefficients and vanishes at $u$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integer}]
Write $f=gh$. If $d=0$, then $g$ is constant and
$\sigma(g)=1\Le\norm{f}_\infty^2$. Assume $d\Ge1$.
Let $\mathbf b\in E(h)$ be the exponent vector selected in
Lemma~\ref{lem:choice}. Its coefficient $h_{\mathbf b}$ is nonzero.
Replace $g,h$ by $h_{\mathbf b}g,h/h_{\mathbf b}$. This preserves
both supports and makes $h_{\mathbf b}=1$. By Lemma~\ref{lem:integral}, each
$g_{\mathbf a}=g_{\mathbf a}h_{\mathbf b}$ is an algebraic integer.
Each coefficient of $h$ is algebraic since its product with a
nonzero $g_{\mathbf a}$ is an algebraic integer.

Let $K$ be the number field generated over $\Q$ by the
coefficients of $g$ and $h$. For each embedding $\tau:K\to\mathbb C$
write $g^\tau,h^\tau$ for the polynomials obtained by applying
$\tau$ to the coefficients. Let $\Gamma$ be the set of these
embeddings. For $\mathbf a\in E(g)$ the field norm
$\prod_{\tau\in\Gamma}\tau(g_{\mathbf a})$ is a nonzero integer.
Indeed, it is a power of the product of the roots of the monic
minimal polynomial of $g_{\mathbf a}$ over $\Q$. This polynomial
has integer coefficients, and each root occurs
$[K:\Q(g_{\mathbf a})]$ times among the images.
The arithmetic--geometric mean inequality gives
\begin{equation*}
 \frac1{|\Gamma|}\sum_{\tau\in\Gamma}|\tau(g_{\mathbf a})|^2
 \Ge\biggl|\prod_{\tau\in\Gamma}\tau(g_{\mathbf a})\biggr|^{2/|\Gamma|}
 \Ge1.
\end{equation*}
Each $\tau\in\Gamma$ fixes $f$, so conjugating coefficients gives
$f=g^\tau h^\tau$ with $E(g^\tau)=E(g)$ and $E(h^\tau)=E(h)$.
The choice of $\mathbf b$ depends only on $E(f)$ and $E(h)$.
Thus \eqref{eq:choice} applies to every conjugate with the same
$\mathbf b$ and $\tau(h_{\mathbf b})=1$. Summing over $\mathbf a\in E(g)$ gives
\begin{equation*}
 \sigma(g)\Le \frac1{|\Gamma|}\sum_{\tau\in\Gamma}\norm{g^\tau}_2^2
          \Le s^{d-1}\norm{f}_2^2.
\end{equation*}
Since $s=\sigma(f)$, we have $\norm{f}_2^2\Le s\norm{f}_\infty^2$,
which proves the theorem.
\end{proof}

\section{Conclusion}\label{sec:conclusion}
We have proved two bounds on the sparsity of factors of a nonzero
multivariate polynomial $f$ of sparsity $s=\sigma(f)$ and individual
degree $d$. Over a field of characteristic $p>0$, every factor $g$
of $f$ satisfies $\sigma(g)\Le s^{d^{4\ln p}}$. If $f$ has integer
coefficients, every complex factor $g$ satisfies
$\sigma(g)\Le s^d\norm{f}_\infty^2$. Both bounds are independent
of the number of variables.

We plan to study how to remove the dependence on $p$ in the
first bound and on $\norm{f}_\infty$ in the second. The general
goal is the bound $\sigma(g)\Le s^{d^C}$ over all fields for an
absolute constant $C$, as in Conjecture~3 of \citet{BV22}.

\Needspace{18\baselineskip}
\appendix
\section{Coordinate projection over arbitrary fields}\label{app:projection}
Projecting the Newton polytope onto at most $s-1$ coordinates
removes the dependence on $n$ in \citet[Theorem~4.2]{BSV20}.
We give a direct proof with an explicit exponent.

\begin{corollary}\label{cor:projection}
Let $K$ be a field and let $0\ne f\in K[X_1,\ldots,X_n]$ have
sparsity $s=\sigma(f)\Ge2$ and individual degree $d$.
Every factor $g$ of $f$ over $K$ satisfies
\begin{equation*}
                         \sigma(g)\Le s^{O(d^2\log s)}.
\end{equation*}
\end{corollary}
\begin{proof}
Write $f=gh$ and let $P\subseteq[0,d]^n$ be the convex hull of
$E(f)$. By Ostrowski's product formula
\citep[Proposition~3.3]{BSV20}, $E(g)+E(h)\subseteq P$.
Indeed, the terms of maximal weight for any linear functional
in the two factors have nonzero product, so the maximal weights
add. Fixing one vector in $E(h)$ gives $\sigma(g)$ distinct
lattice points of $P$.

On the $s$ points of $E(f)$, extend the constant function $1$
to a basis of the span of $1$ and the coordinate functions by
selecting coordinates indexed by $I\subseteq\{1,\ldots,n\}$.
Then $|I|\Le s-1$. Every other coordinate is an affine function
of these on $E(f)$ and hence on $P$.

Fix $\mathbf c\in P\cap\mathbb Z^n$ and put
$m=\lfloor16d^2\ln(2s)\rfloor+1$. We will choose $m$ vectors
of $E(f)$ whose average differs from $\mathbf c$ by less than
$1/2$ in every coordinate in $I$. Start with $\mathbf z=\mathbf0\in\mathbb R^n$ and
put $\Phi(\mathbf z)=\sum_{i\in I}(e^{z_i}+e^{-z_i})$.
At each step choose $\mathbf y\in E(f)$ with
\begin{equation*}
 \sum_{i\in I}(e^{z_i}-e^{-z_i})(y_i-c_i)\Le0.
\end{equation*}
This is possible since the convex combination representing
$\mathbf c$ gives zero when applied to the left sides. Add
$\mathbf u=(\mathbf y-\mathbf c)/(4d^2)$ to $\mathbf z$.
The exponential series gives $e^u\Le1+u+u^2$ for $|u|\Le1$.
Apply this bound to $u_i$ and $-u_i$. The linear terms have
nonpositive sum. Since $|u_i|\Le1/(4d)$, we obtain
\begin{equation*}
 \Phi(\mathbf z+\mathbf u)\Le
 \biggl(1+\frac1{16d^2}\biggr)\Phi(\mathbf z).
\end{equation*}
After $m$ steps,
\begin{equation*}
 \Phi(\mathbf z)\Le 2s\exp\biggl(\frac m{16d^2}\biggr)
        <\exp\biggl(\frac m{8d^2}\biggr).
\end{equation*}
Thus $|z_i|<m/(8d^2)$ for each $i\in I$. The average is
$\mathbf c+4d^2\mathbf z/m$, so rounding in $I$ recovers $\mathbf c$. There are at most $s^m$ sequences, so
$\sigma(g)\Le s^m$. Finally $m\Le34d^2\ln s$ since $s\Ge2$ and $d\Ge1$.
\end{proof}

\Needspace{8\baselineskip}
\section*{Formal verification}
Theorem~\ref{thm:positive}, Theorem~\ref{thm:integer} and
Corollary~\ref{cor:projection} have been verified in Lean~4.36.0.
The \texttt{Lean} directory contains the formal proofs and the verification log.
\par\noindent
\url{https://github.com/xuda-ye-math/Polynomial-Sparse-Bound}

\Needspace{6\baselineskip}
\section*{Declaration of AI use}
The author used GPT-6.3 Astra to review the paper and assist with formal
verification in Lean.

\Needspace{24\baselineskip}
\phantomsection
\bibliographystyle{plainnat}
\bibliography{references}

\begin{thebibliography}{9}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Bhargava et~al.(2020)Bhargava, Saraf, and Volkovich]{BSV20}
Vishwas Bhargava, Shubhangi Saraf, and Ilya Volkovich.
\newblock Deterministic factorization of sparse polynomials with bounded
  individual degree.
\newblock \emph{Journal of the ACM}, 67\penalty0 (2):\penalty0 8:1--8:28, 2020.
\newblock \doi{10.1145/3365667}.
\newblock Theorem numbers refer to
  \href{https://arxiv.org/abs/1808.06655v1}{arXiv:1808.06655v1}.

\bibitem[Bhargava et~al.(2026)Bhargava, Hu, and Shaaban]{BHS26}
Vishwas Bhargava, Ivan Hu, and Ahmed Shaaban.
\newblock On sparsity gaps in symmetric polynomial factors, 2026.
\newblock \href{https://arxiv.org/abs/2612.07697v1}{arXiv:2612.07697v1}.

\bibitem[Bisht and Saxena(2022)]{BS22}
Pranav Bisht and Nitin Saxena.
\newblock Derandomization via symmetric polytopes: Poly-time factorization of
  certain sparse polynomials.
\newblock In \emph{42nd IARCS Annual Conference on Foundations of Software
  Technology and Theoretical Computer Science (FSTTCS)}, volume 250 of
  \emph{Leibniz International Proceedings in Informatics}, pages 9:1--9:19,
  2022.
\newblock \doi{10.4230/LIPIcs.FSTTCS.2022.9}.

\bibitem[Bisht and Volkovich(2022)]{BV22}
Pranav Bisht and Ilya Volkovich.
\newblock On solving sparse polynomial factorization related problems.
\newblock In \emph{42nd IARCS Annual Conference on Foundations of Software
  Technology and Theoretical Computer Science (FSTTCS)}, volume 250 of
  \emph{Leibniz International Proceedings in Informatics}, pages 10:1--10:22,
  2022.
\newblock \doi{10.4230/LIPIcs.FSTTCS.2022.10}.

\bibitem[Boyd(1992)]{Boyd92}
David~W. Boyd.
\newblock Two sharp inequalities for the norm of a factor of a polynomial.
\newblock \emph{Mathematika}, 39\penalty0 (2):\penalty0 341--349, 1992.
\newblock \doi{10.1112/S0025579300015072}.

\bibitem[Dedekind(1892)]{Dedekind1892}
Richard Dedekind.
\newblock {\"U}ber einen arithmetischen {Satz} von {Gau{\ss}}.
\newblock \emph{Mitteilungen der Deutschen mathematischen Gesellschaft in
  Prag}, pages 1--11, 1892.
\newblock Reprinted in
  \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN235693928/LOG_0006.pdf}{\emph{Gesammelte
  mathematische Werke}}, vol.~2, pp.~28--38, 1931.

\bibitem[Pritsker(2001)]{Pritsker01}
Igor~E. Pritsker.
\newblock An inequality for the norm of a polynomial factor.
\newblock \emph{Proceedings of the American Mathematical Society}, 129\penalty0
  (8):\penalty0 2283--2291, 2001.
\newblock \doi{10.1090/S0002-9939-00-05818-4}.

\bibitem[Volkovich(2017)]{Vol17}
Ilya Volkovich.
\newblock On some computations on sparse polynomials.
\newblock In \emph{Approximation, Randomization, and Combinatorial
  Optimization. Algorithms and Techniques (APPROX/RANDOM)}, volume~81 of
  \emph{Leibniz International Proceedings in Informatics}, pages 48:1--48:21,
  2017.
\newblock \doi{10.4230/LIPIcs.APPROX-RANDOM.2017.48}.

\bibitem[von~zur Gathen and Kaltofen(1985)]{GK85}
Joachim von~zur Gathen and Erich Kaltofen.
\newblock Factoring sparse multivariate polynomials.
\newblock \emph{Journal of Computer and System Sciences}, 31\penalty0
  (2):\penalty0 265--287, 1985.
\newblock \doi{10.1016/0022-0000(85)90044-3}.

\end{thebibliography}
\end{document}